\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The exact zero-field phase boundary of the quantum Sherrington-Kirkpatrick model},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Transverse-field spin glasses at zero longitudinal field},
  pdfkeywords={quantum spin glass, phase boundary, local susceptibility, replica symmetry}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Gcal}{\mathcal G}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Law}{Law}

\title{The exact zero-field phase boundary\\
of the quantum Sherrington--Kirkpatrick model}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
At zero longitudinal field, reversing one replica changes the sign
of the overlap \(r\) while preserving its magnitude. We locate the
transition at which the magnitudes begin to fluctuate in the
transverse-field Sherrington--Kirkpatrick model. For every fixed
\(a=\beta\Gamma>0\) and \(b=\beta J>0\), the disorder average of the
within-sample Gibbs variance of \(r^2\) has a strictly positive lower
limit precisely when \(b\chi(a,b)>1\). Here \(\chi\) is the constant-mode
response of the least nonnegative solution of a single-spin equation
on the imaginary-time circle. For \(0<b\leq1\) we have \(b\chi<1\)
at every positive field. For each \(b>1\) there is a unique critical
field \(a_c(b)>0\) at which \(b\chi=1\), with glass order below it.
Throughout the replica-symmetric region \(b\chi\leq1\), including
the boundary, the overlap vanishes in mean square, the self-overlap
concentrates at the least solution and this solution gives the limiting
reduced pressure. The proof combines reflection positivity and spatial
resolvent estimates with a second-moment bound on the local response
obtained by labeling sites with auxiliary replicas. We give rigorous
continuum enclosures at seven couplings.
\end{abstract}

\begin{center}
\end{center}

\section{The model and the phase criterion}\label{sec:model}

Consider \(N\) spin-\(\tfrac12\) sites with Pauli matrices \(X_i,Z_i\)
acting on site \(i\). The exponent in the Gibbs trace is
\[
 K=-\beta H_N
   =\frac{b}{\sqrt N}\sum_{i<j}g_{ij}Z_iZ_j+a\sum_{i=1}^N X_i,
 \qquad g_{ij}\ \text{independent standard normals}.
\]
The longitudinal field is zero. Throughout, \(a=\beta\Gamma>0\) and
\(b=\beta J>0\) are finite and fixed as \(N\to\infty\). We measure time
in units of \(\beta\), so \(\T=\R/\mathbb Z\) has mass one.

For a given realization of the bonds, how much can the magnitude of
the overlap vary between pairs of replicas? Spin reversal changes
its sign even if the magnitude is fixed. We determine where the spread
of magnitudes persists in the full positive quadrant. For \(b\leq1\)
it vanishes at every positive field. For \(b>1\) increasing the field
through a single threshold removes it. Manai and Warzel
\cite[Assumption~1.1 and Theorems~2.1--2.2]{MWParisi} already give
a general quantum Parisi variational principle for the pressure of
the original model, including in the glass regime. Our criterion
concerns the overlap law of the unperturbed Gibbs state.

\subsection{Observables and the single-spin equation}

Let \(\mu_a\) be the law of a fair initial sign that flips at the points
of a rate-\(a\) Poisson process on \([0,1]\), conditioned on an even
number of points. We regard the resulting loop as an element of
\(L^2(\T;\R)\). Write \((\cdot,\cdot)\) for its inner product,
\(m(s)=(\one,s)\), and \(P=\one\otimes\one\), where
\((s\otimes v)(t,u)=s(t)v(u)\). The norm \(\|\cdot\|\) of a kernel is
its Hilbert--Schmidt norm. We denote the operator norm by
\(\|\cdot\|_{\op}\). Unless an operator order is specified, kernel
inequalities hold entrywise almost everywhere.

Replicas are independent samples at fixed disorder from the Gibbs path
law derived below. Brackets denote this conditional expectation, and
\(\E\) averages over disorder. The self-overlap and cross overlap are
\[
 D=\frac1N\sum_i s_i\otimes s_i,\qquad
 R_{12}=\frac1N\sum_i s_i^1\otimes s_i^2 .
\]
The scalar overlap is the constant component of the cross overlap,
\[
 r=r_{12}=(\one,R_{12}\one)=\frac1N\sum_i m(s_i^1)m(s_i^2).
\]
We use the reduced pressure and a measure of the spread of overlap
magnitudes,
\[
 p_N=\frac1N\E\log\Tr e^K-\log(2\cosh a),\qquad
 V_N=\E\big[\av{r^4}-\av{r^2}^{\,2}\big].
\]
The variance is taken \emph{within} a disorder sample. If a sample
supports just a pair of opposite overlaps, even at a magnitude that
depends on the disorder, its contribution to \(V_N\) is zero.

For a real symmetric kernel \(C\) let
\[
 \begin{aligned}
 Z_C(h)&=\int \exp\!\left\{\tfrac{b^2}{2}(s,Cs)+h\,m(s)\right\}\mu_a(\dd s),\\
 F(C)&=\E_{C,0}\,s\otimes s,\qquad
 A(C)=\log Z_C(0)-\tfrac{b^2}{4}\|C\|^2 .
 \end{aligned}
\]
Here \(\E_{C,h}\) uses the normalized weight in \(Z_C(h)\). The parameter
\(h\) probes one loop. It does not enter \(K\). Define
\[
 B=\lim_{j\to\infty}F^j(0),\qquad
 \chi=\chi(a,b)=(\one,B\one)
       =\left.\partial_h^2\log Z_B(h)\right|_{h=0}.
\]
Section~\ref{sec:comparison} proves that \(B\) is the least nonnegative
fixed point. The last identity follows from spin reversal and \(F(B)=B\).
The derivative is dimensionless. On this zero-overlap branch the
response to a local field in physical units is \(\beta\chi\).

\begin{theorem}[Phase boundary]\label{thm:boundary}
For every fixed \((a,b)\in(0,\infty)^2\),
\begin{equation}\label{eq:criterion}
 \begin{aligned}
 b\chi\leq 1:\quad&
   p_N\longrightarrow A(B),\qquad
   \E\av{\|D-B\|^2+\|R_{12}\|^2}\longrightarrow0,\\
 b\chi>1:\quad& \liminf_{N\to\infty}V_N>0 .
 \end{aligned}
\end{equation}
For each \(b>0\), \(\chi(\cdot,b)\) decreases strictly from \(1\)
to \(0\) and is continuous wherever \(b\chi\leq1\).
For \(0<b\leq1\) we have \(b\chi(a,b)<1\) for all \(a>0\).
For each \(b>1\) there is exactly one \(a_c(b)>0\) with
\(b\chi(a_c(b),b)=1\). Then the first alternative holds for
\(a\geq a_c(b)\) and the second for \(0<a<a_c(b)\).
The dichotomy is unchanged if one uses the equal-time
longitudinal overlap \(R_{12}(0,0)\). For every fixed number of replicas,
each \(R_{ij}\) with \(i\ne j\) equals \(r_{ij}P\) up to an error
vanishing in mean square on both sides of the transition.
\end{theorem}

We use \emph{replica symmetric} (RS) for the first alternative and
\emph{spin glass} for the second. This convention places the critical
point on the vanishing-overlap side. It specifies neither the number of
overlap levels in the glass nor a decomposition into pure states.
At finite \(N\) both constant paths and paths with two jumps have
positive Gibbs weight, so \(V_N>0\) even in the RS region.
The distinction is persistence of a positive lower bound as \(N\)
grows. Corollary~\ref{cor:response} identifies the local susceptibility at a
fixed site throughout the first region. Section~\ref{sec:geometry}
discusses the signs in the second.

\subsection{Relation to previous work}

In the classical model of Sherrington and Kirkpatrick~\cite{SK} the
self-overlap is fixed. Indeed, setting \(a=0\) makes all loops constant,
so \(B=P\) and \(\chi=1\). The classical point \((0,1)\) lies on the
edge of our parameter domain. In the quantum model the self-overlap fluctuates
as a two-time kernel. Its contribution to the Gibbs weight matters
even when two independent replicas have zero overlap.

We compare results in units \(J=1\). For independent bonds indexed by
\(i<j\) with variance \(1/N\) in these units,
\[
   \beta_{\mathrm{there}}=b,\qquad \Gamma_{\mathrm{there}}=\Gamma/J=a/b,
   \qquad \beta_{\mathrm{there}}\Gamma_{\mathrm{there}}=a .
\]
In particular a transverse field denoted by \(b\) in these units is
\(a/b\) here. The subtraction of \(\log(2\cosh a)\) in \(p_N\)
leaves the Gibbs law and the quenched--annealed pressure difference
unchanged.

Yamamoto and Ishii~\cite{YI} studied the effect of a transverse
field on the infinite-range Ising spin glass. In Young's calculation
\cite[eqs.~(13)--(14)]{Young} the replicon denominator involves the
mean square of the integrated connected local response. On the
zero-overlap branch the time integral is \(\beta\chi\), giving the
instability condition \(b^2\chi^2=1\). The factor \(1-b^2\chi^2\)
also governs the curvature in Section~\ref{sec:local}. To obtain
both implications in \eqref{eq:criterion} we must control competing
self-overlaps and treat the critical point.

Kiss, Zar\'and and Lovas~\cite[eq.~(26)]{KZL} use the replica
stability condition
\[
 J^2\int P_{\rm RS}(\dd y)\,\widetilde\chi_{\rm st}(y)^2\leq1
\]
to compute a phase diagram by continuous-time quantum Monte Carlo.
At zero longitudinal field and zero overlap the effective field law
is \(\delta_0\). With the time scale above,
\(\widetilde\chi_{\rm st}(0)=\beta\chi\) on our branch. Thus the
marginal stability equation in that calculation is precisely
\(b\chi=1\). The equation is a heuristic prediction for the transition
of the Gibbs law. To our knowledge Theorem~\ref{thm:boundary} gives
the first rigorous two-sided criterion for the spread of overlap
magnitudes in this model. It proves uniqueness of the crossing for
every \(b>1\), includes equality and the whole strip \(0<b\leq1\)
in the RS region, and gives \(\liminf_N V_N>0\) throughout the glass.

Itoi, Fujiwara and Sakamoto~\cite[Theorem~5.1, eqs.~(70)--(72)]{IFS}
bound the difference between the optimized RS bound and a trial
one-step replica-symmetry-breaking (1RSB) bound from below by
\(\min_q\Theta\) in their notation. Strict positivity for some
admissible one-step parameters suffices for a de Almeida--Thouless-type
instability. This compares two variational bounds. Our criterion
decides both regimes directly from the unperturbed overlap law.

Leschke, Rothlauf, Ruder and Spitzer
\cite[Theorem~6.3 and Corollary~6.4]{LRRS} proved equality of
quenched and annealed pressures and absence of spin-glass order for
\(b<1\). The lower bound of Leschke, Manai, Ruder and Warzel
\cite[Theorem~1]{LMRW} gives positive order at low temperature and
weak transverse field. A positive second moment of the overlap alone
allows the antipodal pair for which \(V_N=0\).

Talagrand~\cite{Talagrand} proved the Parisi formula for the
classical pressure. Crawford~\cite{Crawford} established thermodynamic
limit and universality results for quantum spin glasses. Adhikari
and Brennecke~\cite[Theorem~2.1]{AB} expressed the quantum free energy
as a limit of finite-dimensional variational problems. Their ordered
sum has coefficient \(\beta'/\sqrt N\). Pairing the two independent
bonds gives \(b=\sqrt2\,\beta'\), with a path-independent diagonal
term, and their transverse coefficient is \(a\). In the variational
principles of Manai and Warzel~\cite{MWParisi}, the SK covariance
corresponds to \(\widehat\zeta(x)=b^2x^2/2\). The auxiliary problem
in their Theorem~2.3 includes a self-overlap correction.

The distinction is visible in the phase diagram. Manai and Warzel
\cite[eqs.~(2.1)--(2.3) and Theorem~2.3]{MWCorrected} subtract
\(Nb^2\|D\|^2/4\) from the path exponent, up to a path-independent
constant. For that model \(a/b=\tanh a\) separates vanishing overlap
from a strictly positive lower second moment. For our Hamiltonian
\(\tanh(a)/a\) is the free-loop lower bound on \(\chi\).
The comparison terms in Section~\ref{sec:local} disappear at the
physical endpoint. For the original model the sufficient condition
\(a/b>4\tanh a\) of Manai and Warzel
\cite[condition~(2.3), Theorems~2.1--2.2 and Appendix~B]{MWField}
gives absence of replica order at zero longitudinal field. Their
self-overlap estimate centers at the sample Gibbs mean, with a
separate disorder estimate at zero field.

For every \(\Gamma>0\) in units \(J=1\), Yan Ru Pei
\cite[Definition~1, Theorem~1 and Proposition~2]{Pei} proves
annealed equality and vanishing mean order parameter for
\(0<\beta<\beta_2(\Gamma)\), where \(1<\beta_2(\Gamma)\leq\sqrt2\).
For arbitrary \(\beta>0\), Pei's Theorem~4 gives a strict pressure
gap, \(p_{\mathrm{quenched}}<p_{\mathrm{annealed}}\), if every annealed
minimizer \(\psi\) satisfies \(\beta\chi(\psi)>1\).
Corollary~5 gives the gap for \(\Gamma<\tanh(\beta\Gamma)\), and
Corollary~6 formulates the test using the unique minimizer when
\(\beta<\sqrt2\).
In particular Pei's interval already contains \(b=1\) at each
positive \(\Gamma\). Our strict inequality \(b\chi<1\) on
\(0<b\leq1\) includes the endpoint of the range in~\cite{LRRS},
and \eqref{eq:criterion} also applies beyond Pei's sufficient range.
We make no identification of the annealed minimizer with \(B\).
A pressure gap can coexist with vanishing overlap, as the example
in Section~\ref{sec:geometry} illustrates.

Shalunov~\cite[Theorem~2.1]{Shalunov} proves stationarity and a
conditional folded KMS representation for the original model.
Rescaling physical time and frequency by \(t_{\mathrm{phys}}=\beta t\)
and \(\omega=\beta\lambda\) gives the kernel in
\eqref{eq:spectrum} of Section~\ref{sec:reflection}.
His finite-circle identification at and above a zero-temperature
threshold enters the study of the local longitudinal spectral gap
and critical response, with the thermodynamic limit taken before the
zero-temperature limit. Our two-sided criterion for \(V_N\) keeps
\(b\) finite. We derive the spectral representation and spin-system
estimates directly. The recent preprints serve only for comparison.

\subsection{Path representation and proof strategy}

Expand the exponential in the transverse term in time order. Each
\(X_i\) flips the \(i\)-th coordinate, and tracing imposes even parity
at every site. The diagonal exponent integrates along the paths between
insertions. Summing the ordered volumes and the initial signs gives
\[
 \Tr e^K=(2\cosh a)^N Z_N,\qquad
 Z_N=\int e^{H(s)}\mu_a^{\otimes N}(\dd s).
\]
Here \(H(s)=b\sum_{i<j}W_{ij}(s_i,s_j)\), with
\(W_{ij}=W_{ji}=g_{ij}/\sqrt N\) for \(i<j\) and \(W_{ii}=0\).
Diagonal insertions at prescribed times have their time-ordered trace
law. For two path vectors \(s,v\), the covariance is
\begin{equation}\label{eq:cov}
 \E H(s)H(v)=\frac{b^2}{2}\big(N\|R_{sv}\|^2-1\big).
\end{equation}
Indeed, \(\sum_{i,j}(s_i,s_j)(v_i,v_j)=N^2\|R_{sv}\|^2\) and the
diagonal contributes \(N\). The constant in \eqref{eq:cov} cancels
between self and cross terms in Gaussian interpolation.

Write a stationary kernel as \(C(t,u)=C(t-u)\) and its constant row
sum as \(c=(\one,C\one)\). Set \(\rho=1/b\). The difficulty is to
control the self-overlap of an individual draw when a priori even
its constant component can depend on the sample. Three facts connect
this kernel to the two alternatives in \eqref{eq:criterion}.
\begin{enumerate}
\item The laws of \(D\) are tight in Hilbert--Schmidt norm. Almost every
limiting draw is stationary and nonnegative. With \(d=(\one,D\one)\)
it satisfies
\begin{equation}\label{eq:excess}
                    D\geq(d-\rho)_+P .
\end{equation}
Sections~\ref{sec:compact}--\ref{sec:resolvent} prove this bound. The
assertion for individual draws permits localization of the pressure.
\item If \(V_N\to0\) along a subsequence, Section~\ref{sec:magnitude}
shows that \(\E\av{r^2}\to0\) there. Sections~\ref{sec:compact}
and~\ref{sec:resolvent} then give \(D=F(D)\) and \(d\leq\rho\) in
every further limit. Minimality of \(B\) excludes this possibility when
\(\chi>\rho\).
\item For \(\chi\leq\rho\), Section~\ref{sec:lower} gives the pressure
lower bound \(A(B)\). Once \(D\) concentrates at \(B\), the same
argument makes the cross overlap vanish, including at equality.
\end{enumerate}

For the matching upper bound one must control all possible centers of
\(D\). The full annealed partition function can give too much weight to
nearly constant paths. We separate the excess in \eqref{eq:excess} and
introduce a scalar Gaussian comparison field. The field variance and
the remaining kernel must be optimized together. This is the task of
Sections~\ref{sec:comparison}--\ref{sec:local}.

\section{A comparison for the connected response}\label{sec:comparison}

Let \(T(C,h)\) be the covariance kernel of \(s\) under \(\E_{C,h}\).
Operator products below are compositions, while \((C-L)_+\) denotes
the positive part of the entries.

\begin{proposition}\label{prop:comparison}
For symmetric nonnegative \(C,L\) and real \(h\),
\begin{equation}\label{eq:comparison}
 0\leq T(C,h)\leq F(L)+b^2 F(L)(C-L)_+T(C,h).
\end{equation}
The map \(F\) is increasing in the entrywise order. Moreover,
\(T(C,h)\geq e^{-2|h|}F(C)\).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:comparison}]
The last factor in \eqref{eq:comparison} is the response at the actual
field and coupling. We retain this factor by conditioning on the
component of a ghost vertex in a finite Ising model.

\subsection{A finite-graph argument}

On a finite graph with nonnegative bonds \(J_e\), let \(Z^A\) denote
the zero-field partition sum with insertion \(\prod_{i\in A}\sigma_i\)
and uniform spin prior. The exponential series writes it as a sum of
\(\prod_e J_e^{n_e}/n_e!\) over integer currents with odd-degree set
\(\partial n=A\). Repeated source indices cancel in pairs. We recall the
switching argument for these weights (see also~\cite{Aizenman}).
For two currents with identical couplings on a common collection of
edges, fix the other edges. If \(x,y\) are connected in the sum on the
common edges, we can toggle \(x,y\) in both source sets. At fixed sum,
label the parallel copies of each edge. Every assignment to two colors
has the same weight after division by the factorials of the totals.
Choose a path from the uncolored sum alone and exchange colors along
it. This is a weight-preserving involution, with the empty path allowed
when \(x=y\).

Let \(G_J\) be the zero-field two-point matrix. Its entries are
nonnegative and increase in each bond. Indeed the derivative in \(J_{uv}\)
is the four-spin expectation minus \(G_J(i,j)G_J(u,v)\). In currents
with sources \(ij,uv\), the second current connects \(u,v\).
Switching them represents the product as a restricted part of the
four-spin term.

For symmetric nonnegative bond matrices \(J_0,E\) with zero diagonal
and \(J=J_0+E\), we claim
\begin{equation}\label{eq:bond}
              G_J\leq G_{J_0}+G_{J_0} E G_J .
\end{equation}
Use a sourceless current on \(J_0\) and an \(xy\) current on \(J\),
splitting the latter into common bonds \(J_0\) and additional parallel
bonds \(E\). Normalize by the two partition functions. If \(x,y\)
connect in the common sum, switching bounds the contribution by
\(G_{J_0}(x,y)\). Otherwise a path from \(x\) to \(y\) in the second
current uses an additional edge. Count its first such traversal
\(u\to v\) with multiplicity, retaining only the condition that \(x,u\)
connect in the common sum. Removing one copy contributes \(E_{uv}\)
and toggles \(u,v\) in the second current. Switch \(x,u\) on the
common edges. The remaining sources are \(xu,vy\). Dropping the
connection restriction gives \(G_{J_0}(x,u)E_{uv}G_J(v,y)\). Summing
over both orientations proves \eqref{eq:bond}.

For site fields of one sign, reverse all spins if needed and adjoin a
ghost vertex \(o\) with bonds \(|h_i|\) to the sites. In zero field on
the enlarged graph, \(\av{\sigma_i\sigma_o}\) is the mean spin in the
nonnegative field. Switching \(j,o\) in the subtracted product, whose
sources are \(io,jo\), expresses the connected two-point function as
the weight with sources \(ij,\varnothing\) restricted to \(i\) disconnected
from \(o\), divided by \((Z^\varnothing)^2\). Here \(i,j\) connect
in the \(ij\) current.

Let \(S\) be the component of \(o\) in the sum of \emph{two sourceless}
currents and put \(U=S^c\). Then
\begin{equation}\label{eq:ghost}
 T_{ij}=\E_{\varnothing,\varnothing}
       \big[\ind_{\{i,j\in U\}}G_{J|U}(i,j)\big].
\end{equation}
To change the source law, fix the set \(S\). Its internal weight is
the same in the two sums, all crossing edges have count zero, and on
\(U\) the ratio of the remaining sums is the zero-field correlation.
This includes \(i=j\). Restricting to \(S=\{o\}\) gives
\[
 T_{ij}\geq
 \left(\frac{Z^\varnothing(0)}{Z^\varnothing(h)}\right)^2
 G_J(i,j)\geq e^{-2\sum_k |h_k|}G_J(i,j),
\]
since the event uses no ghost bond in either current. For the upper
bound extend matrices on \(U\) by zero. Apply \eqref{eq:bond} there
with \(J_0=\min(J,L)|_U\), replace the first factors \(G_{J_0}\) by
\(G_L\) on the full graph by monotonicity, and average
\eqref{eq:ghost}. This gives the finite version of
\eqref{eq:comparison}.

\subsection{Passage to loops}

The two-state transition matrix gives the law of the free loop sampled
at \(M\) equidistant points as an Ising ring with neighboring coupling
\(\tfrac12\log\coth(a/M)\). Use step paths on cells \(I_i\). For
distinct cells the additional bond is
\(b^2\int_{I_i\times I_j}C(t,u)\dd t\dd u\), and same-cell terms are
constant. Site fields are \(h/M\). The positive part of an integrated
difference is bounded by the integral of its positive part. Step
approximations converge almost surely in \(L^2\) under the free law.
Their tilts are bounded by \(\exp(b^2\|C\|/2+|h|)\), and two-point
functions converge almost everywhere. In the product term the integrand
is dominated by \(b^2|C-L|\) in the two intermediate variables. Dominated
convergence gives all assertions of Proposition~\ref{prop:comparison}.
\end{proof}

\subsection{The least solution and the critical field}

The iterates \(F^j(0)\) increase and have entries at most one.
Dominated convergence gives their limit \(B=F(B)\), which by induction
is dominated by any nonnegative fixed point. It is stationary and
continuous, with
\[
 B(t)\geq F(0)(t)=\frac{\cosh(a(1-2t))}{\cosh a},
 \qquad 0\leq t\leq1 .
\]
The formula follows by summing the two arc counts subject to even
parity. Continuity follows from the bounded density of the tilted law
and the short-arc jump probability. Thus \(\min B>0\), and
\(\|B\|_{\op}=\chi\) by the constant eigenfunction and the Schur bound.

In fact, for all \(a,b>0\),
\[
                 0<\chi=\E_{B,0}m(s)^2<1 .
\]
The free probabilities of no jumps and of exactly two jumps are
\(1/\cosh a\) and \(a^2/(2\cosh a)\), respectively. Both remain
positive under the bounded, strictly positive tilt. A constant loop
has \(m^2=1\), whereas two distinct jumps give both signs positive
time almost surely, so \(m^2<1\). More generally, with any positive
even jump count the two signs both occupy intervals of positive length.
For \(0<b\leq1\) the operator \(B\) is positive semidefinite with
norm at most one, so the weight lies in \([1,e^{1/2}]\) and
\(e^{1/2}<2\). Conditional on two free jumps, \(|m|\) is uniform
on \([0,1]\) by folding the triangular density of their separation.
Keeping just these loops in the numerator of \(1-\chi\) gives
\[
 1-\chi>\frac{a^2}{4\cosh a}\int_0^1(1-u^2)\dd u
          =\frac{a^2}{6\cosh a}.
\]
Thus \(b\chi<1\) on the entire strip, including \(b=1\).

At fixed \(b\), ring comparison and iteration make \(B\) decreasing in
\(a\). The decrease of \(\chi\) is strict. Equal integrals would make
the two ordered continuous kernels identical. At fixed stationary tilt
the right derivative of the correlation at zero is \(-2\E_{\mathrm{tilt}}J_s\),
where \(J_s\) counts jumps of the loop. Indeed, the expected count in
an arc of length \(t\) is \(t\E_{\mathrm{tilt}}J_s\) by stationarity and the
multiple-jump error is \(O(t^2)\) by bounded density. Differentiating
the even-count series in \(\log a\) with the tilt fixed gives
\(\partial_{\log a}\E_{\mathrm{tilt}}J_s=\Var_{\mathrm{tilt}}(J_s)>0\).
The same kernel cannot therefore be fixed at two distinct positive
values of \(a\). The bounds
\[
 \frac{\tanh a}{a}\leq\chi\leq
       \min\left\{1,e^{b^2}\frac{\tanh a}{a}\right\}
\]
follow by integration of the free kernel and comparison of the tilted
density with the free one. They give endpoint limits \(1\) and \(0\).

We next prove the continuity needed to locate the crossing. On compact
positive \(a\)-intervals, uniform density bounds and the short-arc
estimate give equicontinuity of the fixed kernels. The even-count
expansion gives continuity of \(F\) in \(a,C\) in the uniform norm.
A limit from larger fields is a fixed point at the given field and
is bounded above by \(B\) there. Minimality forces equality, proving
right continuity at every \(a>0\).

For left continuity write \(L=F'(B)\) on continuous stationary
symmetric kernels. The bounded spins give a uniform Taylor remainder
of order two by differentiation under the integral. For \(H\geq0\),
monotonicity and \eqref{eq:comparison} with input \(B+\epsilon H\)
give
\[
 0\leq LH\leq b^2 BHB,\qquad
 Q:=LP,\qquad
 Q(t)=\tfrac{b^2}{2}\Cov_{B,0}\big(s(0)s(t),m(s)^2\big).
\]
If \(\chi\leq\rho\), then \(Q\leq b^2\chi^2P\leq P\).
In this case \(Q(0)=0\), so \(P-Q\) is continuous, nonnegative and
has positive integral. Hence
\[
 LQ\leq b^2 BQB\leq (1-\delta)P,\qquad
 \delta=b^2(\min B)^2(\one,(P-Q)\one)>0 .
\]
Consequently \(H=P+Q\) satisfies \(LH\leq H-\delta P\), even at
equality. When \(b\leq2\), even for \(\chi>\rho\), one can take
\(H=P\). Indeed \(\Var_{B,0}(m^2)<1/4\) by the positive mass in
\(0<m^2<1\), so Cauchy--Schwarz gives
\(\sup_t Q(t)<b^2/4\leq1\).
In both arguments \(B+\epsilon H\) is a strict supersolution for
all sufficiently small \(\epsilon>0\). The uniform gap persists
at nearby fields. Iteration from zero there and then
\(\epsilon\downarrow0\) give left continuity.

Now fix \(b>1\), so \(0<\rho<1\). The endpoint limits place
\(a_c=\inf\{a>0:\chi(a,b)\leq\rho\}\) strictly between zero and
infinity. Right continuity gives \(\chi(a_c,b)\leq\rho\). Left
continuity at this point rules out strict inequality by the
definition of the infimum. Strict decrease proves uniqueness and
both strict signs. This argument needs no continuity inside the
glass for large \(b\), where the least solution can jump
(Section~\ref{sec:geometry}).

\section{Optimization in the constant direction}\label{sec:optimization}

For a standard normal \(Z\) and \(c=(\one,C\one)\), define
\[
 \Gcal(C,q)=\E_Z\log Z_C(b\sqrt q\,Z)
            -\frac{b^2}{4}\big(\|C\|^2+2qc\big).
\]
In view of \eqref{eq:excess}, consider the enlarged set of trials
\[
 \Kcal=\left\{(C,q):
 \begin{array}{l}
 C\geq0\ \text{stationary, symmetric and Hilbert--Schmidt},\\
 0\leq c\leq\rho,\quad q\geq0,\quad q(\rho-c)=0
 \end{array}\right\}.
\]

\begin{proposition}\label{prop:max}
If \(\chi\leq\rho\), the unique maximizer of \(\Gcal\) on \(\Kcal\)
is \((B,0)\), with value \(A(B)\).
\end{proposition}

\begin{proof}
The logarithmic term is at most \(b^2\|C\|/2+b\sqrt q\,\E|Z|\).
For \(q>0\) the cost includes \(b^2 q\rho/2\), so maximizing sequences
are bounded. Take a weakly convergent subsequence in kernel space and
a convergent one in \(q\). The constraints are closed for these
topologies. Testing the kernels against each \(s\otimes s\) and using
dominated convergence first over loops and then over \(Z\) gives
convergence of the logarithmic term. The negative squared norm is weakly
upper semicontinuous. A maximum exists.

At a maximum write \(h=b\sqrt q\,Z\), \(u_h=\E_{C,h}m(s)\), and
\[
 T=\E_Z T(C,h),\qquad y=(\one,T\one),\qquad v=\E_Z u_h^2 .
\]
Stationarity makes the mean path constant at every \(h\).
Differentiation and Gaussian integration by parts give
\begin{equation}\label{eq:gradient}
 \partial_q\Gcal=\tfrac{b^2}{2}(y-c),\qquad
 \nabla_C\Gcal=\tfrac{b^2}{2}\{T-C+(v-q)P\}.
\end{equation}
The first identity includes the right derivative at zero by boundedness
of the second field derivative. By \eqref{eq:ghost}, \(T\geq0\).
Consider the segment from \(C\) toward \(T\) at fixed \(q\).
\begin{itemize}
\item If \(q>0\), then \(c=\rho\) and optimization in \(q\) gives
\(y=c\). The segment preserves the row sum, so the \(P\)-term in
the directional derivative vanishes.
\item If \(q=0\) and \(c=\rho\), the right derivative gives
\(y\leq c\), making the segment feasible. Here \(v=q=0\).
\item If \(q=0\) and \(c<\rho\), a short initial segment is feasible,
again with \(v=q=0\).
\end{itemize}
In each case the directional derivative is
\(b^2\|T-C\|^2/2\), forcing \(C=T\). Since
\(T(C,h)\geq e^{-2|h|}F(0)>0\) by Proposition~\ref{prop:comparison},
Gaussian averaging gives the uniform bound
\[
 \min C\ \geq\ \E_Z e^{-2b\sqrt q\,|Z|}\,\min F(0)
            \ =\ \frac{\E_Z e^{-2b\sqrt q\,|Z|}}{\cosh a}>0 .
\]
Here we use the continuous representative of the averaged covariance,
which exists by dominated convergence at fixed times.

Put \(H=(C-B)_+\) and \(u=(\one,H\one)\). Apply \eqref{eq:comparison}
with \(L=B\) and average in \(Z\). Taking positive parts and integrating
yields
\begin{equation}\label{eq:positivepart}
                H\leq b^2 BHC,\qquad u\leq b^2\chi u c .
\end{equation}
If \(u>0\), then \(c=\chi=\rho\) and equality holds in the kernel
inequality almost everywhere, since its nonnegative difference has
integral zero. Yet \(b^2 BHC\geq b^2(\min B)(\min C)u P>0\).
It follows that \(C>B\) almost everywhere, contradicting equal row
sums. We have proved \(C\leq B\).

If \(q>0\), the row sums now force \(C=B\) and \(\chi=\rho\).
Equation~\eqref{eq:comparison} bounds \(\partial_h^2\log Z_B(h)\) by
\(\chi\). Equality for Gaussian-almost every \(h\) of positive variance
would imply equality on the line by continuity. A quadratic logarithm
with positive curvature contradicts \(|m|\leq1\). Thus \(y<\chi\),
which contradicts \(y=c\). For \(q=0\) the identity \(C=T\) reads
\(C=F(C)\), so minimality implies \(B\leq C\). This proves uniqueness.
\end{proof}

\section{Localized Gaussian interpolation}\label{sec:local}

Fix a shell \(\mathcal S=\{\|D-(C+qP)\|<\delta\}\) of positive prior
mass. With independent standard normals \(Z'_i\), independent also of
\(W\), use the interpolating exponent
\[
 \sqrt t\,H(s)+\sqrt{1-t}\,b\sqrt q\sum_i Z'_i m(s_i)
       +(1-t)\frac{b^2}{2}\sum_i(s_i,Cs_i),\qquad 0\leq t\leq1 .
\]
The shell stays fixed. By \eqref{eq:cov} and Gaussian integration by
parts, the derivative of the expected restricted log integral per site
is \(b^2/4\) times the interpolated expectation of
\[
 \|D-C-qP\|^2-\|C+qP\|^2-\|R_{12}-qP\|^2+q^2 .
\]
This completion of squares holds for nonsymmetric cross kernels as well.
Drop the negative square, bound the first square by \(\delta^2\), and
remove the restriction at \(t=0\) for an upper bound. At \(t=1\) the
original interaction is restored. Consequently
\begin{equation}\label{eq:shell}
 \frac1N\E\log Z_N(\mathcal S)
                   \leq\Gcal(C,q)+\frac{b^2\delta^2}{4}.
\end{equation}

\subsection{Local stability at the proposed center}

To keep the center \(B\) fixed in \eqref{eq:shell}, take \(C=B-qP\)
for small \(q\geq0\). The bound is valid without restricting the trials
to \(\Kcal\). For \(U(q)=\Gcal(B-qP,q)\), \eqref{eq:gradient} gives
\[
 \begin{aligned}
 U'(q)&=\frac{b^2}{2}\left(q-\E_Z
            \left[\big(\E_{B-qP,b\sqrt q\,Z}m(s)\big)^2\right]\right),\\
 U(q)&=A(B)+\frac{b^2}{4}(1-b^2\chi^2)q^2+O(q^3).
 \end{aligned}
\]
Indeed sign symmetry and bounded spin cumulants give
\(\E_{B-qP,h}m(s)=\chi h+O(q|h|+|h|^3)\). This identifies the
local change of stability. To control competing centers we use the
global optimization in Proposition~\ref{prop:max}.

\subsection{\texorpdfstring{F\kern0.04em rom}{From} the shell bound to the dichotomy}

For any deterministic restriction of positive mass, differentiation
in the standard disorder vector bounds the Lipschitz constant of its
log integral by \(b\sqrt{(N-1)/2}\). Gaussian concentration
\cite{Ledoux} bounds the chance of a deviation of the per-site value
from its mean by at least \(u>0\) by \(2\exp(-Nu^2/b^2)\).
Jensen's inequality under the prior gives \(Z_N\geq1\), and Jensen's
inequality in the disorder and \eqref{eq:cov} give \(p_N\leq b^2/4\).

Take a subsequence on which \(p_N\to p\) and \(D\) has a limiting law.
Stationarity, symmetry, entrywise nonnegativity and \eqref{eq:excess}
are closed conditions in the strong Hilbert--Schmidt topology.
Indeed the row functional and the positive-part map are continuous.
Once proved almost surely, these conditions hold at every deterministic
support point \(D_*\). Put \(d_*=(\one,D_*\one)\),
\(q=(d_*-\rho)_+\) and \(C=D_*-qP\). Then \((C,q)\in\Kcal\).
In particular \(d_*\leq1\), so \(q=0\) whenever \(b\leq1\).
Every open shell about \(D_*\) has positive lower limiting averaged
Gibbs mass. If \(p>\Gcal(C,q)\), choose
\(\delta\) small enough that the right side of \eqref{eq:shell} is
strictly less than \(p\). Simultaneous concentration of the restricted
and unrestricted log integrals forces the mass of that shell to tend
to zero in probability and hence in mean, a contradiction. Thus
\begin{equation}\label{eq:support}
                         p\leq\Gcal(C,q).
\end{equation}

For \(\chi\leq\rho\), the lower bound in Section~\ref{sec:lower}
gives \(p\geq A(B)\). Proposition~\ref{prop:max} forces every support
point to equal \(B\) and gives \(p=A(B)\). Bounded norms imply mean-square
convergence, and Section~\ref{sec:lower} then gives vanishing of \(R_{12}\).
For \(\chi>\rho\), a subsequence with \(V_N\to0\) would give a
nonnegative fixed point \(D\) with \(d\leq\rho\) by
Sections~\ref{sec:compact}--\ref{sec:magnitude}. This contradicts
\(D\geq B\). This ends the use of \(q\) as a variational parameter.
In Section~\ref{sec:magnitude} it will denote an overlap magnitude.

\section{Compactness, static overlaps and the one-site equation}\label{sec:compact}

\subsection{Tightness and a uniform time estimate}

Loops with at most \(M\) jumps form a relatively compact subset of
\(L^2(\T)\) by the ordered jump-time parametrization. If the average
jump count in each of \(k\) replicas is at most \(L\), at most \(kL/M\)
of the sites must be discarded to impose this cutoff simultaneously.
The empirical laws are therefore tight. The empirical tensors are
relatively compact too, since they can be approximated uniformly by
convex combinations from a compact set of tensors. The closed convex
hull of a compact set in a Hilbert space is compact by finite nets.

The free one-path jump count has exponential moment
\(\cosh(a e^t)/\cosh a\). The prior probability that some average count
exceeds \(L\) is at most \(k e^{-NI_L}\), with \(I_L\to\infty\).
Integrating \(k\) unnormalized Gibbs weights over the disorder costs at
most \(e^{Nk^2b^2/4}\) by \eqref{eq:cov}, while \(Z_N\geq1\). These
estimates give tightness under the averaged Gibbs law and finite covers
at fixed \(L\) for the moment bounds in Section~\ref{sec:lower}.

For a diagonal observable \(U=\sum_i c_i Z_i\) write
\(C_U(t)=\Tr(Ue^{tK}Ue^{(1-t)K})/\Tr e^K\).
In an eigenbasis of \(K\) this is a sum of exponentials with
nonnegative weights, symmetric about \(1/2\). It is convex and
\[
 C_U'(0+)=-\tfrac12\av{[U,[-K,U]]}
          =-2a\sum_i c_i^2\av{X_i}.
\]
Here the brackets for operators are Gibbs traces. Since
\(|\av{X_i}|\leq1\),
\[
 0\leq C_U(0)-C_U(t)\leq 2a\,\dist(t,0)\sum_i c_i^2 .
\]
Condition on one replica, using its fixed-time spins divided by \(N\)
as the coefficients in the other. The mean squared change of
\(R=R_{12}\) under a displacement \(v\) of either time is at most
\(4a\,\dist(v,0)/N\). Change the times successively and average by
Jensen's inequality to obtain
\begin{equation}\label{eq:static}
 \max\left\{\E\av{\|R-rP\|^2},\
            \E\av{|R(0,0)-r|^2}\right\}\leq\frac{8a}{N}.
\end{equation}
The one-site estimate likewise permits replacing any fixed-time spin
by its short time average uniformly in \(N\). Boundedness and
\eqref{eq:static} transfer the second and fourth moments, as well as
the squared conditional second moments, to the equal-time overlap.

\subsection{Deleting and restoring a site}

Delete site \(N\) while retaining the denominator \(\sqrt N\). Write
\(n=N-1\), let \(G\) be the resulting Gibbs law of the old paths \(S\),
and let \(g\) be the independent last Gaussian row. Define
\[
 \begin{aligned}
 L_g(s,S)&=\exp\!\left\{\frac b{\sqrt N}\sum_{i\leq n} g_i(s,S_i)\right\},\\
 z_g(S)&=\int L_g(s,S)\mu_a(\dd s),\qquad Y_g=G z_g .
 \end{aligned}
\]
Sign symmetry gives \(z_g,Y_g\geq1\). For \(p\geq1\) their \(p\)-th
moments in \(g\) are at most \(e^{p^2b^2/2}\) by Jensen's inequality
and Gaussian integration. The full marginal on \(k\) old replicas
has density \(Y_g^{-k}\prod_{j=1}^k z_g(S^j)\) relative to \(G^{\otimes k}\).
This density has bounded moments at fixed \(k\) and is at least
\(Y_g^{-k}\). H\"older's inequality in one direction and truncation
of \(Y_g\) in the other transfer events of vanishing probability
between the two averaged laws. This transfer alone does not identify
limiting expectations. Given the old draws and
the row, the new paths are conditionally independent with laws
\(L_g(s,S^j)\mu_a(\dd s)/z_g(S^j)\). Restoring a site changes
bounded empirical averages by \(O(N^{-1})\). Dropping the denominator
bounds the averaged marginal of one site in \(k\) replicas by
\(e^{k^2b^2/2}\mu_a^{\otimes k}\). These estimates also apply to the
cavity system with effective coupling \(b\sqrt{n/N}\).

We use regular conditional distributions throughout. The sign paths
form a closed subset of the separable space \(L^2(\T)\), and the
Hilbert--Schmidt kernels form a separable Hilbert space. These spaces,
their spaces of probability measures with the weak topology, and
countable products are standard Borel. So is the space of holomorphic
functions with the compact-open topology on a fixed smaller complex
neighborhood of \([-1,1]\) in the strip used below.
Jump cutoffs are Borel by the compact parametrization above, allowing
coincident jumps. At a prescribed time use the limit of right averages
along lengths \(1/j\) when it exists, and \(1\) otherwise. This Borel
choice agrees with the right-continuous paths. The short-average
estimate above permits fixed-time insertions in the limits.

\begin{lemma}\label{lem:one}
Almost every limiting self-overlap \(D\) has a continuous version and
satisfies, for some strictly positive real analytic \(w\) on a
neighborhood of \([-1,1]\),
\begin{equation}\label{eq:one}
 D=\frac{\int s\otimes s\,e^{b^2(s,Ds)/2}w(m(s))\mu_a(\dd s)}
          {\int e^{b^2(s,Ds)/2}w(m(s))\mu_a(\dd s)} .
\end{equation}
If \(\E\av{r^2}\to0\) along the subsequence, then \(D=F(D)\) almost
surely.
\end{lemma}

\begin{proof}
Test the empirical tensor against a bounded continuous function of
itself. By site exchangeability the linear factor can be replaced by
the last site's tensor. In the test function replace the full tensor
by \(D_S=n^{-1}\sum_i S_i\otimes S_i\), using tightness and the
\(O(N^{-1})\) change. Integrate \(L_g(s,S)/Y_g\) in the last row by
completing the Gaussian square. This yields the factor
\(e^{b^2 n(s,D_Ss)/(2N)}\) and the expectation of a reciprocal. Its
denominator is
\[
 \int G(\dd T)\mu_a(\dd v)L_g(v,T)
           \exp\!\left\{\frac{b^2 n}{N}(s,R_{ST}v)\right\},
 \qquad R_{ST}=\frac1n\sum_i S_i\otimes T_i .
\]
By \eqref{eq:static} replace \((s,R_{ST}v)\) by \(m(s)r_{ST}m(v)\),
where \(r_{ST}=(\one,R_{ST}\one)\). The integrated error tends to
zero because both real denominators are at least one by sign symmetry,
the shifts are bounded and \(\E_g L_g(v,T)\leq e^{b^2/2}\). Thus the
multiplier at \(x=m(s)\) is
\[
 w_S(x)=\E_g\left[
  \left(\int G(\dd T)\mu_a(\dd v)L_g(v,T)
    e^{b^2 n x r_{ST}m(v)/N}\right)^{-1}\right].
\]
For \(|\Re x|\leq2\), \(b^2|\Im x|<\pi/4\), the real part of the
denominator is at least \(e^{-2b^2}Y_g/\sqrt2\). On the real segment
Jensen's inequality gives a uniform strictly positive lower bound for
\(w_S\). Normal families now give joint subsequential limits of
\((D_S,w_S)\) with locally uniform convergence in the function coordinate.

Let \(\lambda\) be the limiting cavity law of \(D_S\) and \(w_D\)
the conditional mean of the function given \(D\). The uniform bounds
preserve holomorphy under this conditional average. Write \(I_D\) and
\(J_D\) for the denominator and numerator of \eqref{eq:one} with
\(w=w_D\). The calculation without the tensor factor gives the full
limiting law \(I_D\lambda(\dd D)\). With the factor it gives
\(D I_D\lambda(\dd D)=J_D\lambda(\dd D)\), tested against a countable
determining family and Hilbert-space coordinates. Division by \(I_D>0\)
proves the equation almost surely. The bounded density with respect to
free loops gives continuity in the evaluation times. If
\(\E\av{r^2}\to0\), transfer permits replacing the shift by zero, so
\(w_D\) is constant in its argument and cancels.
\end{proof}

\section{Reflection and the time spectrum}\label{sec:reflection}

Reflection positivity initially applies to functions of half a path.
We will condition it on the entire limiting self-overlap. The key is
that a typical limiting kernel can be recovered measurably from its
restriction to the square of any open semicircle.

\subsection{Analyticity away from the diagonal}

Moving two distinct times independently will give analyticity in
both variables. The linearized equation need not be invertible, so
we shall keep track of the finitely many coordinates it leaves free.
Fix a solution of \eqref{eq:one} and its function \(w\), and denote
the right side by \(\mathcal T(D)\). For small real parameters \(p\)
use circle diffeomorphisms with lifts
\(\phi_p(t)=t+\sum_j p_j f_j(t)\), where the \(f_j\) are periodic real
analytic functions. The pullback \(D_p(t,u)=D(\phi_p(t),\phi_p(u))\)
satisfies \(D_p=\mathcal T_p(D_p)\). In the transformed equation each
jump time has weight \(\phi'_p\), and every time integral in the
quadratic form and \(m\) includes the same Jacobian. This follows
because, conditional on the even count, the unordered jump times are
uniform and a sign at the moved origin is still fair given the points.

On the Banach space of continuous symmetric kernels with supremum
norm, \((p,U)\mapsto\mathcal T_p(U)\) is analytic near \((0,D)\).
For complex arguments sufficiently close to this point, the jump
weights are bounded by a constant to the power of the count, the
exponential is locally bounded, the argument of \(w\) stays inside
its holomorphic neighborhood, and the denominator stays nonzero.
The exponential moments of the count give locally uniform convergence
of the analytic expansions. The derivative in \(U\) at \((0,D)\) is
compact. It averages a centered spin tensor against a bounded quadratic
test. The short-arc jump bound gives equicontinuity on the unit ball.

The linearization \(L=I-\partial_U\mathcal T_0(D)\) may have a kernel.
It is Fredholm of index zero by compactness. Choose a vector \(\ell\)
of integrals against trigonometric polynomials giving coordinates on
\(\ker L\), possible since these integrals separate continuous kernels.
Project onto \(\operatorname{ran} L\) along a finite-dimensional complement by
\(\Pi\). The derivative in \(U\) of
\[
       (p,U)\longmapsto
       \big(\Pi(U-\mathcal T_p(U)),\,\ell(U)\big)
\]
is an isomorphism onto \(\operatorname{ran} L\times\R^{\dim\ker L}\) at
\((0,D)\). Indeed one can solve the range equation and then adjust
the kernel coordinates uniquely. The coordinates \(\ell(D_p)\) are
analytic in \(p\) by changing variables back, using the analytic
inverse diffeomorphism and Jacobian uniformly on the compact circle.
The analytic implicit function theorem with right side
\((0,\ell(D_p))\), and continuity of the actual \(D_p\), now give
analytic dependence in supremum norm. At any two distinct times choose
two functions \(f_j\) whose evaluation matrix is invertible. Evaluation
and the ordinary inverse function theorem show that \(D\) is real
analytic off the diagonal.

\subsection{Borel reconstruction and conditional reflection positivity}

Let \(\mathcal A\) be the subset of \(C(\T^2;\R)\) consisting of
functions real analytic on \(\T^2\setminus\{t=u\}\). We give the
measurability details. In a countable analytic atlas take closed
rectangles \(K_0\) with rational endpoints contained in the off-diagonal
charts, with interiors covering that open set. For each such rectangle
require that the restriction extend to a holomorphic function bounded
by an integer \(M\) on the complex \(1/j\)-neighborhood of the rectangle
in the chart, for some positive integers \(M,j\). For fixed \(M,j\)
this is a closed condition in the real uniform norm. A sequence of
extensions has a locally uniformly convergent subsequence by the normal
family theorem, and its limit agrees with the uniform limit on \(K_0\).
Real analyticity gives these extensions by compactness and uniqueness
of the local power series on overlaps. Conversely the extensions imply
real analyticity in the interiors. Thus \(\mathcal A\) is a countable
intersection of countable unions of closed sets, hence Borel.

For any open semicircle \(I\), the maps
\[
 \mathcal A\longrightarrow L^2(\T^2),\quad U\longmapsto U,
 \qquad
 \mathcal A\longrightarrow L^2(I^2),\quad U\longmapsto U|_{I^2}
\]
are continuous injections for the uniform topology on the domain.
For the second map, equality almost everywhere first gives equality
on \(I^2\) by continuity. Analytic continuation on the connected
off-diagonal set gives equality there, then continuity gives equality
on the diagonal. The Lusin--Souslin theorem~\cite{Kechris} gives Borel
images and Borel inverses because \(\mathcal A\) is a Borel subset of
a Polish space. In particular, every bounded Borel test of the full
limiting kernel is a measurable test of the half-square, up to a null
set. Extend the inverse by the zero kernel off its Borel image.

Let \(\theta\) be reflection about the diameter bounding \(I\), acting
on both arguments of the kernel. At fixed disorder, condition on the
spin configurations at both endpoints. Free bridge factorization
and additivity of \(H\) in time make the two halves independent with
identical laws after reflection. For a real bounded test of the
half-square the conditional product mean is therefore a square.
Integrating over the endpoints and then the disorder gives
\[
                 \E\av{f(D)f(\theta D)}\geq0 .
\]
The inequality passes to the limit first for bounded continuous
half-square tests and then for bounded Borel ones by \(L^2\)
approximation and reflection invariance of the law. Reconstruction
allows us to take the test \(f(D)-f(\theta D)\) for any bounded Borel
\(f\) of the full kernel. Its reflected product is the negative of
its square. A countable separating family therefore gives
\(\theta D=D\) almost surely. Use a countable dense set of reflections
and continuity. Products of reflections give invariance under all
simultaneous translations, for almost every individual \(D\).

Take \(I=(0,1/2)\). Before reflecting, insert a real linear combination
of one site's spins at times \(t_i\in I\) and then average the product
over sites. The same tests of \(D\), now squared in the limit, give
\[
       \E\left[f(D)^2\sum_{i,j}a_i a_j D(t_i+t_j)\right]\geq0 .
\]
Fixed-time evaluations can first be replaced by short averages by
Section~\ref{sec:compact}. Rational coefficients and times suffice,
followed by continuity. Testing on events of \(D\) proves positive
semidefiniteness of the kernel \(D(t+u)\) on \(I^2\) almost surely.
In particular \(D\geq0\) by taking \(t=u\).

\subsection{Spectral representation and spatial insertions}

The Bernstein--Widder theorem for exponentially convex functions
\cite{Widder} applies by positivity of the midpoint kernel on \((0,1)\).
It gives a bilateral Laplace representation about \(1/2\). Reflection
symmetry and uniqueness pair the positive and negative frequencies.
Since \(D(0)=1\) by \eqref{eq:one}, continuity at zero and monotone
convergence give
\begin{equation}\label{eq:spectrum}
 \begin{gathered}
 D(t)=\int_{[0,\infty)} k_\omega(t)\,\nu_D(\dd\omega),\qquad
 k_\omega(t)=\frac{\cosh(\omega(1/2-t))}{\cosh(\omega/2)},\\
                         \nu_D([0,\infty))=1 .
 \end{gathered}
\end{equation}
If \(e=\nu_D(\{0\})\), then \(D\geq eP\). To prove
\eqref{eq:excess} we still need to bound \(d-e\).

The same time spectrum construction applies to the conditional mean
of a spatial insertion. For a positive semidefinite matrix \(A_N\)
measurable in the disorder with \(\|A_N\|_{\op}\leq M\) deterministically,
form in a single replica
\[
 Q_N(t,u)=N^{-1}s(t)^\top A_Ns(u),\qquad
 |Q_N(t,u)-Q_N(v,u)|\leq M\sqrt{2-2D(t,v)} .
\]
Along joint subsequences the conditional mean of the limit given
\(D\) is a continuous stationary kernel with a representation as in
\eqref{eq:spectrum} of mass at most \(M\). Indeed, take limits at
rational times. Short-time averaging identifies the rational entries
of \(D\) with its continuous version. The displayed estimate in each
argument gives a continuous extension, and Riemann approximation in
mean identifies the integrated entries. Joint translation invariance
and pathwise stationarity of \(D\) give stationarity of the conditional
mean. For conditional reflection positivity factor \(A_N\) by its
square root, insert the corresponding linear combinations of spins at
fixed disorder, and sum. The same half-square tests apply. The
representation follows as above, simultaneously for countably many
prescribed sequences of such matrices.

To recover the representing measures measurably, take the space of
finite positive measures on \([0,\infty)\) of mass at most \(M\)
with the weak topology. The map
\[
 \nu\longmapsto
 \left(\int k_\omega(t)\,\nu(\dd\omega)\right)_{t\in\mathbb Q\cap(0,1)}
\]
is Borel by bounded continuity of each integrand. It is injective by
continuity in time and uniqueness of the paired bilateral Laplace
representation. Lusin--Souslin gives a Borel inverse on the image,
which we extend by the zero measure elsewhere. This recovers
\(\nu_D\) with \(M=1\) and, with the appropriate norm bound, the
measures of the conditional means of \(Q_N\) in the limit.
Their zero atoms and integrated transforms are measurable as well.

\section{Spatial resolvent estimates}\label{sec:resolvent}

We use the spatial resolvent on all nonconstant time modes to bound
the part of the constant response carried by positive frequencies.
For the contradiction in Section~\ref{sec:magnitude} a single spatial
label would control only the square of an average response. We need
the average of its square. A diagonal matrix of labels built from
auxiliary replicas will separate sites according to their responses.

We specify the simultaneous limits used below. From any subsequence
under consideration first extract joint limits of the empirical laws
for finite tuples of replicas and of the reference variables used in
Section~\ref{sec:magnitude}. These laws allow a countable family of
partitions to be chosen with null internal boundaries. Refine diagonally
for these partitions, the prescribed spatial insertions, time modes,
rational times, short averages and reflections, a countable dense set
in the upper half-plane, rational real \(z>2\) and the sequences
\(z+\ii/j\). Include all finite replica counts, distinct rational
assignments to the labels, rational admissible \(u,\epsilon\) below,
countable determining tests and cutoffs exhausting \(q>0\).
Marginal tightness suffices for tightness in the countable product.
In each joint limit fix regular conditional versions and intersect
the events of probability one \emph{before} making any choice that
depends on the limiting data. Continuity or analytic uniqueness
then extends the identities. Here and in Section~\ref{sec:magnitude},
unless otherwise indicated, \(\E\) and \(\Prob\) refer to the joint
law of the disorder and the sampled replicas, including any anchor.

\subsection{The conditional transform}

Fix \(k\) and sample \(k\) replicas at the same disorder. Label each
site from a finite alphabet. The labels and a vector \(x\) with
uniformly bounded entries are functions of these paths alone. Assign
the letters distinct real values \(v\) and put them on the diagonal
of \(V\). Changing the numerical assignment leaves the partition
of the sites fixed. For \(\Im z>0\) set \(U=(zI-W-V)^{-1}\).
For a function \(f\) of the labels write
\[
 \begin{aligned}
 p_{N,v}&=N^{-1}\#\{i:V_{ii}=v\},&
 c_N(f)&=N^{-1}x^\top f(V)x,\\
 g_f&=N^{-1}\Tr f(V)U,&
 T_f&=N^{-1}x^\top U f(V)x .
 \end{aligned}
\]
Write \(g=g(z)\) and \(T=T_1\) for \(f=1\). Here \(g(z)\) denotes
a normalized trace, distinct from the Gaussian row in
Section~\ref{sec:compact}. Denote the limiting frequencies by \(p_v\)
and the limit of \(c_N(f)\) by \(c(f)=\sum_v c_v f(v)\).

Let \(\mathcal F_k\) be the \(\sigma\)-field generated by the limit of
\[
  N^{-1}\sum_i\delta_{(s_i^1,\ldots,s_i^k)}
\]
together with the limiting path statistics used for signs, labels,
vector and localization, including \(p_v,c_v\). Retaining the statistics of
all prefixes gives a filtration.
A sampled anchor and any disjoint pair used for a cutoff count among
the \(k\) draws. The fresh draw \(k+1\) represents the derivative of
the Gibbs normalizer alone. It enters neither the tests nor the labels,
\(x\) or the cutoff. Even when several values of \(k\) occur in the
joint limit, each identity uses its own \(\mathcal F_k\).

Let \(\lambda_N\) be a bounded nonnegative continuous cutoff on these
sampled data with limiting value \(\lambda\), allowing \(\lambda_N=1\).
For each label indicator \(f\), and hence for every \(f\), suppose
\begin{equation}\label{eq:coeff}
 \begin{aligned}
 N^{-1}x^\top f(V)s^j(t)&=c_N(f)\alpha_j(t)+o(1)
                       &&(1\leq j\leq k+1),\\
 \sum_{j=1}^k\int_{\T}\alpha_j(t)s^j(t)\dd t&=x,\qquad
 \alpha_{k+1}=0 .
 \end{aligned}
\end{equation}
The first line means convergence in probability in \(L^2(\T)\)
under the measure weighted by \(\lambda_N\). The coefficients are
bounded and the second line is exact at finite \(N\). Set
\(t_f=\E[T_f^{\mathrm{lim}}\mid\mathcal F_k]\) and \(t=t_1\), where
\(T_f^{\mathrm{lim}}\) is the joint limit coordinate. On \(\{\lambda>0\}\)
we claim
\begin{equation}\label{eq:resolvent}
 \begin{aligned}
 g_f&=\sum_v\frac{p_v f(v)}{z-v-g},&
 t_f&=(1+bt)\sum_v\frac{c_v f(v)}{z-v-g},\\
 H(z)&=\sum_v\frac{c_v}{z-v-g},&
 t&=\frac{H(z)}{1-bH(z)} .
 \end{aligned}
\end{equation}
The trace solution has nonpositive imaginary part.

Integrate by parts in the independent \(W_{ij}\), \(i<j\), of
variance \(1/N\). Under \(\partial_{W_{ij}}\) hold the sampled paths,
their signs, the label indicators, \(x\), the path tests and the
cutoff fixed. Differentiating the \(k\) normalized Gibbs factors
introduces the multiplier
\[
 b\sum_{l=1}^{k+1}d_l(s_i^l,s_j^l),\qquad
 d_l=1\ (l\leq k),\quad d_{k+1}=-k .
\]
At fixed paths \(\partial_{W_{ij}}U=U(E_{ij}+E_{ji})U\), where
\(E_{ij}\) is the matrix unit. The normalized trace of
\(U(zI-V)=I+UW\), with the label test inserted, has leading
contraction \(g g_f\). The other contraction is a trace of a product of
two resolvents and the bounded test divided by \(N^2\). It and the
omitted diagonal terms are \(O(N^{-1})\) at fixed \(\Im z>0\) by
\(\|U\|_{\op}\leq1/\Im z\). The Gibbs contribution is also
\(O(N^{-1})\), being \(N^{-2}\) times finitely many integrated
bilinear forms with bounded operator and vectors of norm \(O(\sqrt N)\).
For the trace equation we may also multiply a bounded path test by a
fixed polynomial in the normalized traces and their conjugates.
We differentiate these extra factors separately. Each entry derivative
of a normalized trace is \(O(N^{-1})\), so contracting it against
\(N^{-2}\sum_{i\ne j}|U_{ij}|\) costs \(o(1)\). This permits testing
against the conjugate of the trace residual and gives
\[
 g_{(z-v)f}-\sum_v p_{N,v} f(v)-g g_f\longrightarrow0
       \quad\text{in mean square}.
\]
The limiting scalar solution is unique. Taking imaginary parts gives
\(\sum_v p_v|z-v-g|^{-2}<1\), so subtraction of two solutions and
Cauchy--Schwarz force equality of the solutions.

For the vector equation use symmetry of \(U\) to write
\[
 T_{(z-v)f}=c_N(f)+
       N^{-1}\sum_{i\ne j}(Ux)_i W_{ij} f(V_{jj})x_j .
\]
Differentiating \((Ux)_i\) gives \(U_{ii}(Ux)_j+U_{ij}(Ux)_i\).
The first term produces \(g T_f\), while the second and the omitted
diagonal cost \(O(N^{-1})\) by the norm bound. The Gibbs contribution
up to that error is
\[
 b\sum_l d_l\int_{\T}
       \big[N^{-1}(Ux)^\top s^l(u)\big]
       \big[N^{-1}x^\top f(V)s^l(u)\big]\dd u .
\]
At fixed \(\Im z>0\) the first bracket is uniformly bounded.
The error in replacing the second by \eqref{eq:coeff} is bounded in
\(L^2(\T)\) and tends to zero in localized probability. Thus the
integrated error tends to zero in localized mean. Exact reconstruction
and \(\alpha_{k+1}=0\) leave \(b c_N(f)T\). Test against
\(\lambda_N\) times bounded continuous functions of the sampled data
and disintegrate the limiting identity. Since the trace solution is
determined by the frequencies, on \(\{\lambda>0\}\) we obtain
\[
       (z-v-g)t_{\ind_v}=c_v(1+bt)
\]
for each label indicator \(\ind_v\). Summing gives
\eqref{eq:resolvent}. If \(c(1)>0\) then \(\Im H<0\), while for
\(c(1)=0\) the vector transform vanishes.

In particular \(T\) is the transform, with convention
\((z-\xi)^{-1}\), of the positive spectral measure of \(x/\sqrt N\)
for \(W+V\). We extract these measures jointly. Their masses are bounded
and their supports are tight by the norm estimate below for \(W\) and
boundedness of \(V\) for each fixed assignment. The conditional mean
of the limiting measure given \(\mathcal F_k\) has transform \(t\),
first on the countable dense set and then throughout the upper
half-plane. No positivity of a mixed transform \(T_f\) is required.

\subsection{Spectral support and a stability inequality}

For real \(u>\max v\) put \(L_p(u)=u+\sum_v p_v/(u-v)\). For each
fixed such \(u\) and \(\epsilon>0\), with probability tending to one at
most a bounded number of eigenvalues exceed
\(L_{p_N}(u)+\epsilon\), uniformly over all labelings. To see this,
fix a deterministic labeling. On the unit sphere the variance of the
increments of \(y^\top Wy\) is at most
\(4(1-(y^\top y')^2)/N\), bounded by the increment variance of
\(2h^\top y/\sqrt N\) for a standard normal vector \(h\). Gaussian
comparison for expected suprema~\cite{LT}, followed by completion of
squares, gives
\[
 \begin{aligned}
 \E\lambda_{\max}(W+V)
 &\leq\E\sup_{\|y\|_2=1}\left(2h^\top y/\sqrt N+y^\top Vy\right)\\
 &\leq u+\E\sum_i\frac{h_i^2}{N(u-V_{ii})}=L_{p_N}(u).
 \end{aligned}
\]
The common deterministic shift \(y^\top Vy\) is allowed by the
log-sum-exponential proof of comparison. The sum of the top \(m\)
eigenvalues is a supremum over rank-\(m\) orthogonal projections,
hence \(\sqrt{2m/N}\)-Lipschitz in the standard Gaussian coordinates.
Its expectation is at most \(mL_{p_N}(u)\). The probability of \(m\)
exceedances is at most \(e^{-Nm\epsilon^2/4}\). For alphabet size \(s\),
a union bound over \(s^N\) assignments works for any fixed
\(m>4\log(s)/\epsilon^2\). Taking \(V=0\), \(u=1\) and applying the
same estimates to \(W,-W\) gives \(\|W\|_{\op}\leq2+o(1)\) in
probability. The edge \(2\) belongs to the matrix \(W\) of variance
\(1/N\) off the diagonal and is independent of the coupling \(b\).

The projection hypothesis in the next lemma is imposed
separately for each fixed assignment of distinct rational values to
the alphabet, each rational \(u>\max v\), rational \(\epsilon>0\)
and each localization \(\lambda_N\). Fix an integer
\(m>4\log(s)/\epsilon^2\). Let \(\Pi_N\) be the spectral projection
\[
       \ind_{(L_{p_N}(u)+\epsilon,\infty)}(W+V),
\]
set equal to zero if its rank exceeds \(m\). This choice is Borel by
finite-dimensional spectral calculus. The required estimate is
\(\E[\lambda_N\|\Pi_N x\|_2^2/N]\to0\). The rank estimate alone
controls only the number of exceptional directions. Rationals are
convenient here. The proof works with any countable dense family
of assignments.

\begin{lemma}\label{lem:stability}
Suppose \eqref{eq:coeff} holds and numerical values can be assigned
to the labels from a countable dense family. Suppose also that
projections selected using \(W\) and the labels onto a bounded number
of exceptional eigendirections capture vanishing normalized squared
mass of \(x\) in expectation. Then, almost surely on the region in
question,
\begin{equation}\label{eq:stability}
                     b^2\sum_{p_v>0} c_v^2/p_v\leq1 .
\end{equation}
\end{lemma}

\begin{proof}
Test the positive spectral measure against bounded nonnegative
continuous functions of \(\xi-L_{p_N}(u)\) supported in
\((\epsilon,\infty)\). After multiplication by \(\lambda_N\), the
expectations vanish in the limit by the projection hypothesis.
The discarded rank event costs \(o(1)\) by bounded mass. The moving
threshold is continuous in the frequencies, so the same tests vanish
for the conditional mean measure on \(\{\lambda>0\}\). Taking a
countable determining family, then \(\epsilon\downarrow0\) and the
infimum over rational \(u>\max v\), bounds its support above by
\(\inf_{u>\max v} L_p(u)\). This holds on one event for all the
assignments.

If \eqref{eq:stability} failed, positive \(h_v\) could be chosen with
\(\sum_v p_vh_v^2<1\) and \(b\sum_v c_vh_v>1\), by scaling \(c_v/p_v\)
and approximating zeros. A label of zero frequency carries zero mass
because \(x\) has bounded entries. On the common event choose new
values \(v\) near \(-1/h_v\), taking distinct negative rationals
so that the two strict inequalities still hold with \(h_v\) replaced
by \(-1/v\). The frequencies and masses follow their letters.
On \(u\geq0\), \(L_p'(u)=1-\sum_v p_v/(u-v)^2>0\), and for some
\(u_0>0\) one has \(b\sum_v c_v/(u_0-v)=1\). At \(z_0=L_p(u_0)\)
the trace solution continues analytically with
\(g(z_0)=\sum_v p_v/(u_0-v)\). Indeed the local inverse \(u(z)\)
has positive derivative, giving negative imaginary part to
\(\sum_v p_v/(u(z)-v)\) just above the real axis. Uniqueness identifies
this branch. Formula~\eqref{eq:resolvent} now has a pole at
\(z_0>L_p(0)\), strictly above the support bound. Indeed \(H(z_0)=1/b\)
and its derivative there is strictly negative. Such a pole is impossible
for the transform of the conditional measure.
\end{proof}

When \(V=0\) and \(\E\av{r^2}\to0\), take \(k=1\) and
\(x_i=m(s_i^1)\). Equation~\eqref{eq:coeff} holds with \(\alpha_1=1\)
by stationarity of \(D\) and \eqref{eq:static}, and \(c(1)=d\).
The spectral support is contained in \([-2,2]\). For this single label
\[
 g(z)=\frac{z-\sqrt{z^2-4}}{2},\qquad g(z)\sim z^{-1},\qquad
 t(z)=\frac{d}{z-g(z)-bd}.
\]
If \(bd>1\), there is a pole at \(bd+1/(bd)>2\). Thus \(bd\leq1\).
Together with Lemma~\ref{lem:one}, this proves the fixed-point
restriction used in Section~\ref{sec:local} when the overlap vanishes.

\subsection{Bounding the positive-frequency contribution}

For \(l\geq1\) let \(f_l(t)=\sqrt2\cos(2\pi lt)\),
\(x_i=(f_l,s_i^1)\), \(V=0\), and put
\(D_l=\int_{\T} D(t)\cos(2\pi lt)\dd t\). The stationary limit has
\(f_l\) as eigenfunction with eigenvalue \(D_l\). For a fresh replica
the coefficient vanishes by \eqref{eq:static} since \(P f_l=0\),
regardless of \(r\). Thus \eqref{eq:coeff} holds with \(\alpha_1=f_l\)
and \(c(1)=D_l\). The conditional transform in \eqref{eq:resolvent}
is
\[
                        \frac{D_l}{z-g(z)-bD_l}.
\]
Here \(D_l\geq0\) as a limit of normalized squared norms.
The one-label spectral measure is supported in \([-2,2]\).
If \(bD_l>1\), the displayed expression has a pole on the selected
branch at \(bD_l+(bD_l)^{-1}>2\), contradicting that support.
Thus \(bD_l\leq1\) simultaneously for every \(l\geq1\), without the
vanishing-overlap assumption needed for the constant mode. Since
\(z-g(z)>1\) for real \(z>2\), the denominator stays nonzero there
even when \(bD_l=1\).

Fix rational \(z>2\). Use \(A_N=(zI-W)^{-1}\) on
\(\{\|W\|_{\op}\leq 2+(z-2)/2\}\) and zero elsewhere. This positive
semidefinite spatial insertion has norm at most \(2/(z-2)\).
First let \(N\to\infty\) at \(z+\ii\eta\) with \(\eta>0\) fixed.
Discarding the complementary event costs \(o(1)\) at this fixed
\(\eta\). On the retained event the resolvent identity bounds the
operator norm difference from \(A_N\) by \(4\eta/(z-2)^2\).
We may now send \(\eta\downarrow0\), with no uniformity required as
\(z\downarrow2\).

Let \(T_l^{\mathrm{lim}}(z)\) be the limiting coordinate of
\(N^{-1}x^\top A_Nx\). The conditional transform just obtained depends
only on \(D\), and \(\sigma(D)\subseteq\mathcal F_1\). Hence
\[
 \E[T_l^{\mathrm{lim}}(z)\mid D]
 =\E\!\left[\E[T_l^{\mathrm{lim}}(z)\mid\mathcal F_1]\mid D\right]
 =\frac{D_l}{z-g(z)-bD_l}.
\]
The quadratic form is the integral of \(Q_N\) against
\(f_l\otimes f_l\). Thus this is the \(l\)-th Fourier coefficient of
the conditional mean insertion from Section~\ref{sec:reflection}.
Denote its representing measure by \(\nu_z\).

Keep \(z\) fixed and vary the time frequency \(w\). For any finite
positive measure in \eqref{eq:spectrum}, set
\[
 H_\nu(w)=\int_{\omega>0}
       \frac{2\omega\tanh(\omega/2)}{w^2+\omega^2}\,\nu(\dd\omega),
                  \qquad \Re w>0 .
\]
Integration of \(k_\omega\) shows that \(H_\nu(2\pi l)\) is the
\(l\)-th Fourier coefficient for \(l\geq1\). The transform identity
therefore gives
\begin{equation}\label{eq:continuation}
 (z-g(z))H_{\nu_z}(w)-bH_{\nu_D}(w)H_{\nu_z}(w)-H_{\nu_D}(w)=0
\end{equation}
at \(w=2\pi l\). These points have no finite accumulation point.
To prove uniqueness in \(\Re w>0\) we use bounded type. Indeed,
\(wH_\nu(w)\) has nonnegative real part by pairing the fractions
\(1/(w+\ii\omega)\) and \(1/(w-\ii\omega)\). The paired integral
converges locally uniformly. By the Cayley transform \(wH_\nu(w)\)
is a quotient of bounded analytic functions, as is \(1/w\). These
quotients are closed under sums and products. If the left side of
\eqref{eq:continuation} were nonzero as an analytic function, its
bounded analytic numerator in the disk would have zeros at
\((2\pi l-1)/(2\pi l+1)\). Their distances from the unit circle have
divergent sum, contrary to the Blaschke condition~\cite{Rudin}.
This establishes \eqref{eq:continuation} throughout the half-plane.

Let \(w\downarrow0\) on the positive axis. Monotone convergence gives
\(H_{\nu_D}(0+)=d-e\), and \(H_{\nu_z}(0+)\) is finite and nonnegative
since \(2\tanh(\omega/2)/\omega\leq1\). If \(d>e\),
\eqref{eq:continuation} forces \(b(d-e)<z-g(z)\). Let rational
\(z\downarrow2\) to get \(b(d-e)\leq1\), which is immediate also if
\(d=e\). Since \(D\geq eP\) and \(e\geq0\), this proves
\eqref{eq:excess}.

\section{Excluding a single nonzero overlap magnitude}\label{sec:magnitude}

\begin{proposition}\label{prop:magnitude}
On any subsequence along which \(V_N\to0\), one has
\(\E\av{r^2}\to0\).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:magnitude}]
Even if \(V_N\to0\), a random pair of opposite overlaps could in
principle survive. We first orient the replicas so that such a pair
would give one positive overlap. The response of a restored spin
will then have to satisfy two incompatible moment bounds.

For two disjoint replica pairs,
\(\E\av{(r_{12}^2-r_{34}^2)^2}=2V_N\). Comparison with a further
disjoint pair gives vanishing mean square differences also for pairs
sharing an index. Thus in any joint limit all absolute overlaps have
one possibly random value \(q\in[0,1]\). Here and below \(q\) denotes
this magnitude. At finite size set
\[
 q_N=\av{r^2}^{1/2},\qquad
 q_N^\circ=\big(G^{\otimes2} r_{ST}^2\big)^{1/2}.
\]
The first reference uses the full disorder and the second the old
disorder of Section~\ref{sec:compact}. Since
\(\E\av{(r^2-q_N^2)^2}=V_N\) and
\((|r|-q_N)^2\leq|r^2-q_N^2|\), the full magnitude concentrates
about \(q_N\). The disjoint-pair estimate transfers to the old law,
giving the same conclusion there with \(q_N^\circ\).
Compare both references to the same sampled pair, whose overlap
changes by at most \(2/N\) upon deletion. The two-way transfer of
negligible events gives \(q_N-q_N^\circ=o_{\Prob}(1)\) under either
joint law of old disorder, new row and old draws.

Fix a continuous nonnegative \(\psi\) supported in \([\delta,1]\)
with \(\delta>0\). In the cavity calculation we replace \(\psi(q_N)\)
by \(\psi(q_N^\circ)\) in bounded expectations \emph{before integrating
the new row}. Thus the localization is fixed under Gaussian projection.
In the integration by parts of Section~\ref{sec:resolvent} we instead
apply \(\psi\) to the absolute overlap of a disjoint sampled pair, so
that the cutoff is a function of paths alone. Each replacement costs
\(o(1)\). We exhaust \(q>0\) by countably many such cutoffs.

\subsection{Alignment by an independent replica}

First consider deterministic laws of \(M/\sqrt N\), where
\(M_i=m(s_i)\). Suppose the absolute inner product of two independent
draws converges in probability to a constant \(q>0\). Diagonalize the second moment
matrix in decreasing eigenvalue order. The mean squared inner product
of two independent tails beyond coordinate \(j\) equals the sum of
squares of the remaining eigenvalues, at most \(1/(j+1)\) since the
trace is at most one. Along a subsequence the finite coordinates
converge in law to those of a vector in the unit ball of \(\ell^2\).
The tail bound gives joint convergence of the inner products of any
fixed number of independent draws. The coordinate and norm Borel
structures on this ball agree, since squared norms are limits of
finite coordinate sums.

Any two points of the norm support of the limiting law have absolute
inner product \(q\), by continuity and independence. Taking equal
points shows that their squared norms are \(q\). Equality in
Cauchy--Schwarz confines the support to one antipodal pair. Orient
each sample by the sign of its product with an independent anchor
replica, taking the sign to be \(+1\) at zero. This is a Borel rule
and the probability of a tie tends to zero.
The oriented pair products converge to \(q\), and integration of
additional draws gives the same limit for the squared norm of the
oriented mean and the product of a draw with that mean.

This deterministic implication is uniform as the concentration error
tends to zero with the reference bounded away from zero. Otherwise a
contradicting subsequence could be chosen with convergent reference
and the preceding argument repeated. Markov's inequality therefore
gives the assertion in probability for typical disorder and anchors.
For a fixed set of replicas, orientations obtained using two different
common anchors agree up to a single simultaneous flip with probability
tending to one. We use tests invariant under that flip.

\subsection{Restoring the last site}

Retain the normalization \(\sqrt N\) with \(n=N-1\). Conditional on
the old disorder, take an independent anchor of law \(G\) solely to
orient the old paths. Write \(G^+\) for the law of an oriented draw
given the old disorder and this anchor. Reverse the new spin with
the old path. The prior is even and \(L_g(-s,-S)=L_g(s,S)\).
Consequently, for \(k\) draws the exact joint law of old and new
paths at fixed row \(g\), in these orientations, is
\[
 \prod_{j=1}^k
 \left\{G^+(\dd S^j)\frac{z_g(S^j)}{Y_g}\,
          \frac{L_g(s_j,S^j)}{z_g(S^j)}\mu_a(\dd s_j)\right\}.
\]
The anchor used solely for orientation receives no factor. If an
anchor's spins enter a covariance, a label or an empirical test,
include it among the \(k\) draws with its own factor and new path,
using another independent old anchor for orientation. The same
weighting applies to a sampled cutoff pair. By alignment, transfer
and the \(2/N\) bound, the old and full choices of orientation agree
up to one common reversal with probability tending to one on the
localized region. We use this freedom only for common-flip invariant
tests.

Put \(v=G^+ M\), \(\gamma=\|v\|_2^2/n\) and
\(a_S(t)=n^{-1}\sum_i v_i S_i(t)\). Alignment gives
\(\gamma-q_N^\circ\to0\) in localized probability. We may discard
\(\gamma<\delta/2\) there. Let \(\eta_N\) be the law of \(D_S\) under
\(G^+\) given the old disorder and anchor. Define the one-spin
quantities below with the same parameter \(q_N^\circ\) for every draw
at finite size. In these formulas \(q\) stands for \(q_N^\circ\)
until we take the limit.
\[
 \begin{aligned}
 z_D(h)&=\int \exp\!\left\{\tfrac{b^2}{2}(s,(D-qP)s)+h\,m(s)\right\}
                 \mu_a(\dd s),\\
 \nu_{D,h}(\dd s)&=z_D(h)^{-1}
       \exp\!\left\{\tfrac{b^2}{2}(s,(D-qP)s)+h\,m(s)\right\}\mu_a(\dd s),\\
 m_D(h)&=\partial_h\log z_D(h),\qquad
 \chi_D(h)=\partial_h^2\log z_D(h).
 \end{aligned}
\]

\subsection{Integration over the Gaussian row}

Project \(g\) onto \(v\) and its orthogonal complement. The retained
field is \(h_N=b\,g\cdot v/\sqrt N=b\sqrt{n\gamma/N}\,Z\), where
\(Z\) is standard normal and independent of the old data. Put
\(Y_0(h)=\int z_D(h)\eta_N(\dd D)\) and \(D_j=D_{S^j}\).
After averaging over the row, the preceding joint law can be replaced
in localized expectations by the old sampling law
\((G^+)^{\otimes k}\) and the law of \(Z\), multiplied by
\[
    \prod_{j=1}^k \frac{z_{D_j}(h_N)}{Y_0(h_N)}
              \prod_{j=1}^k \nu_{D_j,h_N}(\dd s_j).
\]
At fixed \(k\) the error is \(o(1)\) uniformly against products
\(\Phi_N F(s_1,\ldots,s_k)\) with both factors bounded by one,
where \(\Phi_N\) is any row-independent test of the old data.
The estimate compares two integrals at the same finite size and
allows \(\Phi_N\) to vary with \(N\).

For an extra oriented draw \(T\) we have
\(a_S=\int R_{ST}\one\,G^+(\dd T)\). Thus \eqref{eq:static} and
alignment give \(a_S-q_N^\circ\one\to0\) in time \(L^2\) in localized
probability. The coefficient of \(h_N\) is then
\((s,a_S)/\gamma=m(s)+o_{\Prob}(1)\) uniformly for unit paths.
The residual Gaussian exponents for \(S,T\) have covariance kernel
\[
 \frac{b^2 n}{N}\left(R_{ST}-\frac{a_S\otimes a_T}{\gamma}\right).
\]
For \(T=S\) this differs from \(b^2(D_S-q_N^\circ P)\) by a term
tending to zero in Hilbert--Schmidt norm in localized probability.
For distinct draws the entire block tends to zero by alignment and
\eqref{eq:static}. These estimates are uniform when paired with unit
new paths. At bounded \(|h_N|\), all residual variances and exponential
moments of a fixed sum are bounded. Gaussian integration therefore
replaces any fixed product of numerator factors in mean, with its
diagonal blocks giving the displayed one-spin tilts. The bounds in
Section~\ref{sec:compact} and the Gaussian exponential moments of
\(h_N\), of conditional variance at most \(b^2\), remove the truncation.

The numerator and denominator use the same row. Since \(z_g(S)\)
is invariant under reversal, \(Y_g=G^+z_g\). Expand
\[
        \E\!\left[\psi(q_N^\circ)|Y_g-Y_0(h_N)|^2\right].
\]
Use two independent oriented draws for \(Y_g^2\) and one for
\(Y_gY_0(h_N)\). With the same old cutoff, residual integration in
both terms gives \(\E[\psi(q_N^\circ)Y_0(h_N)^2]+o(1)\).
Thus the displayed expectation tends to zero. We have \(Y_g\geq1\)
and \(Y_0(h_N)\geq e^{-b^2/2}\) by spin symmetry, positivity of \(D\)
as an operator and \(q_N^\circ\leq1\). On this range \(y^{-k}\) has
Lipschitz constant at most \(k e^{(k+1)b^2/2}\). Cauchy--Schwarz and
the uniform second moment of the integrated absolute numerator
allow us to replace \(Y_g^{-k}\) by \(Y_0(h_N)^{-k}\) even in the
presence of that numerator. We can now integrate the residual row
in the numerator with the denominator fixed. This proves the
replacement estimate.

\subsection{The limiting mixture}

Take a joint weak limit of \((q_N^\circ,\eta_N)\), the sampled old
statistics and \(Z\). Tightness of the random laws follows from that
of their averages. Indeed, choose compact sets \(K_j\) with expected
outside mass at most \(\epsilon 2^{-j}/j\). Except on a set of
probability at most \(\epsilon\), every outside mass is then at most
\(1/j\), giving a tight family. Write \((q,\eta)\) for the limiting
old environment. Under the old sampling law, testing
\(\prod_j f_j(D_j)\) against bounded continuous functions of
\((q_N^\circ,\eta_N)\) gives the same integrals as testing
\(\prod_j\eta_N(f_j)\). Passing to the limit for continuous bounded
\(f_j\) gives conditional law \(\eta^{\otimes k}\) for the old
diagonals.

On the localized region \(n\gamma/N-q_N^\circ\to0\) in probability.
Thus \(h_N\) converges jointly with the old data to \(b\sqrt q\,Z\).
At bounded field the kernels and weights are continuous in
\(D,q,h\) on the norm-bounded domains, by dominated convergence.
In particular \(Y_0(h)\) passes to \(Y(h)=\int z_D(h)\eta(\dd D)\).
The Gaussian tail bounds above again remove the field truncation.
Consequently the replaced integrals pass to the limit for bounded
continuous tests of jointly converging coordinates, and for bounded
tests whose discontinuity sets have limiting measure zero.
Uniformity in the finite replacement gives no convergence assertion
for arbitrary sequences of bounded tests.

Identify the limiting finite measures on a determining class and
then disintegrate. This gives conditional identities for Borel tests
under the limiting law. Given the old environment on \(q>0\), the
restored diagonals and new paths have the mixture
\[
 \gamma_q(\dd h)\prod_{j=1}^k
    \big\{\eta_h(\dd D_j)\nu_{D_j,h}(\dd s_j)\big\},
 \qquad \eta_h(\dd D)=\frac{z_D(h)}{Y(h)}\eta(\dd D),
\]
where \(\gamma_q=\Law(b\sqrt q\,Z)\). The reweighting integrates
to one at each \(h\). When testing further old statistics, retain
their joint law with the draws, multiply it by
\(\prod_{j=1}^k [z_{D_j}(h)/Y(h)]\), and attach the new paths.
Conditioning on a statistic of several draws can destroy independence.
At this stage the diagonal law \(\eta_h\) may still depend on the
field \(h\).

\subsection{Why the response is common on the whole support}

Fix a bounded continuous function \(f\) of the self-overlap. In the
full law, condition on disorder and a common independent anchor, and
let \(\av{\cdot}_+\) denote oriented sampling under that conditioning.
For \(f_j=f(D_j)\) and \(r^+_{13}=N^{-1}M^{1,+}\cdot M^{3,+}\),
independence of four draws gives the exact identity
\[
 \frac1N\sum_i\Cov_+\big(f(D),M_i^+\big)^2
    =\av{(f_1-f_2)(f_3-f_4)r^+_{13}}_+ .
\]
Replacing \(r^+_{13}\) by \(q_N\) makes the right side zero by
independence. Alignment makes the replacement error vanish in mean
after localization. Average over the full disorder and the anchor
with weight \(\psi(q_N)\). Only now use site exchangeability to
replace the spatial average on the left by the squared covariance
at site \(N\).

Write this last square with the same four draws, replacing
\(r^+_{13}\) by \(M_N^{1,+}M_N^{3,+}\). The expression is invariant
under a simultaneous flip. Delete site \(N\) in the \(D_j\)'s and
replace the cutoff by \(\psi(q_N^\circ)\) as above. If the cutoff
is realized by a disjoint pair, both paths receive their weights
until its test has become \(\psi(q)\) in the limit. The pair then
integrates to one. Given the old environment and \(h\), a restored
magnetization has conditional mean \(m_{D_j}(h)\) given \(D_j\).
The four draws are independent under this conditioning, so the
square stays inside the field integral. We obtain
\[
 \E\!\left[\psi(q)\int
    \Cov_{\eta_h}\big(f(D),m_D(h)\big)^2\,\gamma_q(\dd h)\right]=0 .
\]
The outer expectation here is over the limiting old environment.
Use a countable collection of cutoffs covering \(q>0\) and a countable
determining class of bounded continuous \(f\)'s on kernel space.
Nonnegativity and Fubini's theorem give a single event of probability
one on which, for \(\gamma_q\)-almost every \(h\), all these covariances
vanish. Equivalently, the finite signed measure
\[
 \left(m_D(h)-\int m_{D'}(h)\eta_h(\dd D')\right)\eta_h(\dd D)
\]
vanishes. Indeed it integrates to zero against the entire determining
class, which separates its positive and negative parts.

For each such \(h\), strict positivity of \(z_D(h)\) gives
\(\supp\eta_h=\supp\eta\). Continuity of \(D\mapsto m_D(h)\) then
extends the almost sure constancy to every \(D\in\supp\eta\). This
set of good \(h\)'s is dense in \(\R\) since \(q>0\). Continuity in
\(h\) yields, simultaneously,
\[
    m_D(h)=m_{D'}(h)\quad
    \text{for all }D,D'\in\supp\eta\text{ and all }h\in\R .
\]
Within this environment write \(m_0(h)\) for the common function
and \(\chi_0(h)\) for its derivative. Boundedness of \(m(s)\) allows
differentiation at every real field. Integration gives
\[
 K(h)=\exp\!\left(\int_0^h m_0(u)\dd u\right),\qquad
 z_D(h)=z_D(0)K(h),\qquad Y(h)=Y(0)K(h).
\]
Thus the common factor \(K(h)\) cancels and
\[
          \eta_h(\dd D)=\eta_0(\dd D)
              =\frac{z_D(0)}{Y(0)}\,\eta(\dd D).
\]
The residual weight \(z_D(0)/Y(0)\) remains. The diagonals need
not coincide. The common response and its derivative can now be
read measurably from any sampled \(D_j\) and \(q\).

\subsection{The empirical site law}

On \(q>0\) let \(\mu\) be a limiting empirical law of the oriented
site tuples, symmetrized under a simultaneous flip. We claim that
almost surely, given \(q\) and the sampled kernels \(\mathbf D=(D_j)_j\),
\(\mu\) equals the symmetrization of
\begin{equation}\label{eq:site}
                   \int\gamma_q(\dd h)\prod_j\nu_{D_j,h}.
\end{equation}
For a bounded continuous common-flip invariant site function \(F\),
write \(K_F(q,\mathbf D)\) for its integral against \eqref{eq:site}.
Multiply the finite empirical average of \(F\) by the cutoff and a
bounded continuous test \(\Phi\) of the symmetrized empirical measure
itself, the diagonals and the reference. After disorder and anchor
averaging, exchangeability replaces that average by \(F\) at the last
site. Deletion changes empirical integrals of bounded tests by
\(O(N^{-1})\) up to the common flip, with a negligible exceptional
event. Tightness and continuity therefore allow the test \(\Phi\)
to be evaluated on the old data.

In the limiting joint law with this test present, each ratio
\(z_{D_j}(h)/Y(h)\) is independent of \(h\) by the cancellation above.
Only the new paths still depend on \(h\), so their integral gives
\(K_F(q,\mathbf D)\) even with the old empirical measure retained.
Taking the limiting full law on both sides gives
\[
 \E\!\left[\psi(q)\Phi(\mu,\mathbf D,q)
          \big\{\mu F-K_F(q,\mathbf D)\big\}\right]=0 .
\]
In particular \(\Phi=\mu F-K_F(q,\mathbf D)\) is admissible by
bounded continuity. The resulting square has zero expectation
on each localization. A countable determining family of symmetrized
site functions identifies the random empirical measure almost surely
on \(q>0\).
For \(F=m(s_1)m(s_2)\), alignment gives \(\mu F=q\), hence
\begin{equation}\label{eq:q}
                       q=\E_Z\big[m_0(b\sqrt q\,Z)^2\big].
\end{equation}
By Section~\ref{sec:reflection} and transfer, each \(D_j\) is stationary.
Under \(\nu_{D_j,h}\) the mean of \(s(t)\) is \(m_0(h)\) and that of
\(m(s)s(t)\) is \(\chi_0(h)+m_0(h)^2\), by stationarity and integration
in \(t\).

\subsection{A second moment of the response}

At fixed disorder take two primary replicas, \(\ell\) auxiliary
replicas and a common anchor independently. Orient the first
\(\ell+2\) to the anchor. Include the anchor and the disjoint cutoff
pair among the \(k\) sampled paths of Section~\ref{sec:resolvent}.
Let \(x=(M^{1,+}-M^{2,+})/\sqrt2\). Label site \(i\) by the interval
of a finite partition of \([0,1]\) containing
\[
                 \left|\ell^{-1}\sum_{j=3}^{\ell+2}M_i^{j,+}\right|.
\]
Choose nested partitions with mesh tending to zero and internal
endpoints outside the union of the atom sets of the averaged limiting
laws for all finite \(\ell\). This union is countable, so bin tests
have null discontinuity sets in the limiting laws. Let \(B_v\)
denote the event for the bin assigned value \(v\). For each fixed
tuple of sampled diagonals and \(q\) on the event of \eqref{eq:site},
the weights in \eqref{eq:resolvent} are
\[
            p_v=\Prob(B_v),\qquad
            c_v=\E[\ind_{B_v}\chi_0(h)] .
\]
Indeed, given \(h\) in \eqref{eq:site}, the primary difference is
centered with second moment \(\chi_0(h)\). Its product with an oriented
spin in primary replica 1 or 2 has mean \(\pm\chi_0(h)/\sqrt2\).
For any auxiliary, anchor, cutoff or fresh spin this product has
mean zero even after imposing the label, since the primary difference
is centered and independent of the other paths given \(h\). To compute
these moments apply the empirical law also to the enlarged tuple
containing the fresh spin, orienting all the paths to an extra
independent anchor. Alignment changes the original orientations only
by a common sign, and the products in oriented coordinates are
invariant under it. The fresh path is used here to verify its zero
coefficient, never to form a label, a test or \(x\).

Returning to the original coordinates, \eqref{eq:coeff} holds with
\(\alpha_1,\alpha_2\) the orienting signs times \(1/\sqrt2,-1/\sqrt2\),
respectively, and all other coefficients zero. This gives exact
reconstruction. For the first line of \eqref{eq:coeff}, approximate
the bounded \(L^2(\T)\)-valued spin functions by finite-dimensional
projections uniformly on compact path sets. Tightness controls the
complements and the bin boundaries are null. Thus the first line
holds in time \(L^2\) in localized probability.

For the projection hypothesis in Lemma~\ref{lem:stability}, condition
on the field \(\mathcal H\) generated by \(W\), the auxiliaries,
anchor and cutoff pair. Draw \(x,x'\) from two independent primary
pairs under this conditioning. For \(M_*=\E[xx^\top/N\mid\mathcal H]\),
\[
 \E[(x^\top x'/N)^2\mid\mathcal H]=\Tr M_*^2=\|M_*\|_{\HS}^2 .
\]
The four oriented cross products in \(x^\top x'/N\) approach the
same magnitude with cancelling signs. Hence
\(\E[\psi(q_N)\|M_*\|_{\HS}^2]\to0\).
For every orthogonal projection \(\Pi\) of bounded rank selected
from these conditioning data,
\[
  \E[\|\Pi x\|_2^2/N\mid\mathcal H]
     =\Tr(\Pi M_*)\leq\sqrt{\operatorname{rank}\Pi}\,\|M_*\|_{\HS}.
\]
In particular \(\Pi_N\) constructed from \(W\) and the auxiliary
labels is \(\mathcal H\)-measurable. Cauchy--Schwarz gives the required
vanishing with \(\psi(q_N)\) for each fixed assignment and rank bound.
Returning to the sampled disjoint-pair cutoff costs \(o(1)\) by
boundedness. In this way no derivative of a disorder-dependent Gibbs
average enters the resolvent calculation.

First we take \(N\to\infty\) along the joint subsequence at fixed
\(\ell\), partition, assignment and cutoff and apply \eqref{eq:stability},
then let \(\ell\to\infty\) at fixed partition, and finally refine
the nested partitions to mesh zero.
On the common event we may use the same \(D_1,q\) to read the
response in every finite tuple. Given \(h\), the auxiliary mean has
expectation \(m_0(h)\) and variance at most \(1/\ell\), uniformly
in the auxiliary diagonals. The two constant paths have positive
mass, so \(\chi_0(h)>0\). Hence \(|m_0(h)|\) is nonatomic under
\(\gamma_q\) for \(q>0\). The probabilities and weighted probabilities
therefore converge to those for the bins of \(|m_0(h)|\). Empty bins
cost nothing since \(c_v^2/p_v\leq p_v\) for \(p_v>0\).

At fixed partition the resulting sum in \eqref{eq:stability} is the
squared \(L^2(\gamma_q)\) norm of the conditional expectation of
\(\chi_0(h)\) given the bin of \(|m_0(h)|\). Since \(m_0\) is odd and
strictly increasing and \(\chi_0\) is even, \(|m_0(h)|\) determines
\(\chi_0(h)\). The conditional expectations converge in \(L^2\)
under refinement. Exhausting \(q>0\) by the chosen cutoffs gives
\begin{equation}\label{eq:second}
                       b^2\E_Z\big[\chi_0(b\sqrt q\,Z)^2\big]\leq1 .
\end{equation}

Finally \(Z\mapsto m_0(b\sqrt q\,Z)\) is bounded, odd and strictly
increasing for \(q>0\). The Gaussian Poincar\'e inequality is strict
for this function, since equality in the Hermite expansion requires
an affine function. Thus \eqref{eq:q} and \eqref{eq:second} imply
\[
 q=\E_Z\big[m_0(b\sqrt q\,Z)^2\big]
     < b^2 q\,\E_Z\big[\chi_0(b\sqrt q\,Z)^2\big]\leq q .
\]
This excludes \(q>0\) in every joint limit. Boundedness gives
\(\E\av{r^2}\to0\) along the original subsequence.
\end{proof}

\section{The pressure lower bound and the critical point}\label{sec:lower}

\begin{proposition}\label{prop:lower}
If \(b\chi\leq1\), then \(\liminf_N p_N\geq A(B)\). If in addition
\(\E\av{\|D-B\|^2}\to0\), then \(\E\av{\|R_{12}\|^2}\to0\).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
We restrict both moments to paths with self-overlap near \(B\).
At \(b\chi=1\) the quadratic cost of a cross overlap can cancel.
Strictness of the one-spin moment bound will give a uniform loss
away from zero even in that case.

\subsection{A strict bound for single-loop moments}

Let \(\mu_B\) denote the normalized zero-field tilted single-loop law
at the fixed point \(B\). For \(f\in L^2(\T;\R)\),
\begin{equation}\label{eq:subgaussian}
 \log\E_{\mu_B} e^{(f,s)}
           \leq \tfrac12(|f|,B|f|)\leq\tfrac12\chi\|f\|_2^2 ,
\end{equation}
with strict inequality between the outer terms for \(f\ne0\).
Indeed, on the finite ring replace fields by their absolute values,
using the expansion in hyperbolic sines and cosines and nonnegative
zero-field product moments. Along the resulting nonnegative ray,
\eqref{eq:ghost} and bond monotonicity bound the second derivative of
the log moment by its zero-field value. Pass to loops by cell integrals
and integrate twice. The last bound uses \(\|B\|_{\op}=\chi\). Equality
at nonzero \(|f|\) would make the log moment quadratic on an interval
along the ray and then on the entire real line by analyticity. Its
growth is at most linear, whereas its variance at zero is positive
because of the two constant paths. This gives strictness.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} restricted moments}

Take the cell \(\|D-B\|\leq\delta\) with average jump count at most
a fixed large \(L\). Write \(X\) for its partition integral. Gaussian
integration using \eqref{eq:cov} and a change of product measure to
\(\mu_B^{\otimes N}\) give the exact exponent in \(\E X\),
\[
                 NA(B)-b^2/4+Nb^2\|D-B\|^2/4 .
\]
The cell has tilted probability tending to one by the law of large
numbers for \(L\) sufficiently large. Hence \(\E X\geq e^{NA(B)-o(N)}\).
For \(\E X^2\) the corresponding exponent after both changes of
measure is
\[
 2NA(B)-b^2+
   \frac{Nb^2}{4}\big(\|D_1-B\|^2+\|D_2-B\|^2\big)
   +\frac{Nb^2}{2}\|R\|^2 .
\]
Let \(\mathcal R_L\) be the strong Hilbert--Schmidt closure, over
all \(N\), of the cross kernels attainable by two replicas each with
average jump count at most \(L\). This set is compact by
Section~\ref{sec:compact}. Choose a finite \(\epsilon\)-net with
centers \(J\in\mathcal R_L\), independent of \(N\), covering the
original two-replica event. In particular \(\|J\|\leq1\).
Condition on the first replica in the cell. Only in bounding the
conditional probability of an individual ball
\(\|R-J\|\leq\epsilon\) do we drop the second replica's cell
restriction. Exponential Markov with test \(Nb^2(J,R)_{\HS}\)
bounds the log probability per site by
\[
 -b^2\|J\|^2+b^2\epsilon\|J\|
       +\frac1N\sum_i\log\E_{\mu_B}
             \exp\!\left\{b^2(J^\top s_i^1,s)\right\}.
\]
By \eqref{eq:subgaussian} the last term is at most
\[
 \frac{b^4\chi}{2}\Tr(J^\top D_1 J)
          \leq\frac{b^4\chi}{2}(\chi+\delta)\|J\|^2 .
\]
Adding the cross exponent per site leaves at most
\(\tfrac{b^2}{2}(b^2\chi^2-1)\|J\|^2+O_b(\epsilon+\delta)\)
uniformly over the net. For fixed \(L,\delta,\epsilon\) the
logarithm of its cardinality divided by \(N\) tends to zero.
Taking the exponential rate as \(N\to\infty\), then letting
\(\epsilon\downarrow0\), gives
\[
        \limsup_{N\to\infty}\frac1N\log\E X^2
                  \leq 2A(B)+O_b(\delta+\delta^2).
\]
Paley--Zygmund at half the mean gives \(Z_N\geq e^{NA(B)-o(N)}\)
with probability at least
\(\exp\{-N O_b(\delta+\delta^2)-o(N)\}\), with arbitrarily small
slack in the exponent. A lower limiting mean pressure below \(A(B)\)
would contradict Gaussian concentration along that subsequence for
sufficiently small fixed \(\delta\). This proves the lower bound.

\subsection{Uniform loss away from zero at equality}

For \(b\chi<1\) the negative coefficient gives a strict exponential
loss on \(\|R\|\geq\eta>0\) when \(\delta,\epsilon\) are small.
At equality, consider only balls meeting this event. Their centers
have norm at least \(\eta/2\) for \(\epsilon<\eta/2\). If there were
no uniform loss, we could let \(\delta,\epsilon\downarrow0\) with
\(L\) fixed, extract strongly convergent centers in \(\mathcal R_L\)
and take weakly convergent empirical laws of the first paths.
Write \(J,\pi\) for the limits. The second tensor of \(\pi\) is \(B\),
by testing the first cell constraint against Hilbert--Schmidt kernels.
The log moment integrand is bounded, continuous in the path and
uniformly Lipschitz in the center on this set. The limiting excess per site
from the cross term and the probability bound is
\[
 -\tfrac{b^2}{2}\|J\|^2+
      \int\log\E_{\mu_B}\exp\!\left\{b^2(J^\top s,v)\right\}\pi(\dd s),
\]
where the inner expectation is over \(v\). If \(J^\top s\ne0\) on
a set of positive \(\pi\)-mass, \eqref{eq:subgaussian} is strict
there. The integral is strictly less than
\(b^4\chi\,\Tr(J^\top B J)/2\leq b^2\|J\|^2/2\). Otherwise the
integral vanishes. Both cases contradict a loss tending to zero.
Compactness gives a uniform gap, which absorbs the self-overlap errors
for sufficiently small \(\delta\).

Once \(D\) concentrates at \(B\), both replicas belong to the cell
with high probability by the jump count bound. The expected restricted
numerator for \(\|R\|\geq\eta\) is at most \(e^{2NA(B)-c_\eta N}\)
for some \(c_\eta>0\) and all large \(N\). Divide on the event
\(Z_N^2\geq e^{2N(A(B)-\xi)}\) with \(0<2\xi<c_\eta\). The complement
has probability tending to zero by the pressure lower bound and
concentration. This proves vanishing in probability and hence in mean
square by boundedness.
\end{proof}

Combining Proposition~\ref{prop:lower} with the support argument
of Section~\ref{sec:local} and Propositions~\ref{prop:max}
and~\ref{prop:magnitude} proves \eqref{eq:criterion}. The strict
strip bound and the unique crossing for \(b>1\) in
Section~\ref{sec:comparison}, together with the time estimate
\eqref{eq:static}, complete the proof of Theorem~\ref{thm:boundary}.

\subsection{The susceptibility of an individual site}

For one site let \(\chi_{i,N}\) be the derivative of its longitudinal
magnetization with respect to a dimensionless static field at that
site, evaluated at zero. The integrated insertion rule and spin
reversal give \(\chi_{i,N}=\av{m(s_i)^2}\).

\begin{corollary}\label{cor:response}
For \(b\chi\leq1\), including equality, \(\chi_{i,N}\to\chi\) in
disorder mean square. In particular,
\begin{equation}\label{eq:local}
 b^2\lim_{N\to\infty}\E\chi_{i,N}^2=b^2\chi^2
       \begin{cases}
           =1 & b>1,\ a=a_c(b),\\
           <1 & 0<b\leq1,\ a>0,\\
           <1 & b>1,\ a>a_c(b).
       \end{cases}
\end{equation}
\end{corollary}

\begin{proof}
By exchangeability take \(i=N\). The transfer estimates of
Section~\ref{sec:compact} give \(D_S\to B\) and \(R_{ST}\to0\) in
probability in the cavity. For \(f=1\) or \(m^2\), put
\[
 Y_f=G\int f(s)L_g(s,S)\mu_a(\dd s),\qquad
 I_f=\int f(s)e^{b^2(s,Bs)/2}\mu_a(\dd s).
\]
Gaussian integration gives \(\E Y_f\to I_f\). In the second moment the
resulting exponent is
\[
       \frac{b^2 n}{2N}
       \big[(s,D_Ss)+(v,D_Tv)+2(s,R_{ST}v)\big].
\]
It is bounded, so \(\E Y_f^2\to I_f^2\). As \(Y_1\geq1\), the ratio
\(Y_{m^2}/Y_1\) converges in mean square to \(I_{m^2}/I_1=\chi\).
\end{proof}

In the glass, \(\chi\) in \eqref{eq:criterion} continues to denote
the response of the zero-overlap fixed point. Corollary~\ref{cor:response}
does not identify the physical susceptibility there.

\section{Signed overlaps and the scope of the criterion}\label{sec:geometry}

For any fixed array, \eqref{eq:static} implies \(R_{ij}=r_{ij}P\)
for all \(i\ne j\) in every limiting law. A nonconstant time spectrum
can survive in \(D\). The reduction to a scalar cross overlap leaves
the geometry of its absolute values undetermined.

There is a quantitative obstruction for \emph{signed} overlaps in
the unselected ensemble. Consider the three squared overlaps
\(A=r_{12}^2\), \(B'=r_{34}^2\) and \(C'=r_{13}^2\). Independence
conditional on disorder and replica exchangeability give, under the
joint law,
\[
 2V_N=\E\av{(A-B')^2}\leq\Prob(A\ne B')\leq 2\Prob(A\ne C').
\]
On a triple whose magnitudes are not all equal, apply independent fair sign
flips to the three replicas. These preserve the law. If the largest
magnitude is unique, make that edge negative. If two edges tie for
the largest magnitude, make one negative and the other positive.
The sign multipliers on any two distinct edges are independent, so
the prescribed event has probability at least \(1/4\). In either case
there is a unique smallest signed overlap. Exchangeability gives
\begin{equation}\label{eq:signed}
        \Prob\{r_{12}<\min(r_{13},r_{23})\}\geq V_N/12 .
\end{equation}
The same argument within every limiting array gives the bound with
the corresponding limit of \(V_N\), since it uses only bounded moments,
sign invariance and exchangeability. On multiples of \(P\) the
positive semidefinite order agrees with scalar order. Thus in the
glass the unselected signed array violates the ultrametric inequality
with probability bounded away from zero.

A pressure gap measures a different effect. For example, take
\((b,a)=(20,41)\) and put \(c_0=\tanh(a)/a\). If an iterate of
\(F\) has row sum at most \(1/b\), integrating \eqref{eq:comparison}
with \(L=0\) bounds the next row sum by \(y\leq c_0+bc_0y\).
Since \(2bc_0<1\), iteration gives
\(\chi\leq c_0/(1-bc_0)<1/b\). Yet the constant paths alone, of
prior mass \((\cosh a)^{-N}\), give by \eqref{eq:cov}
\[
 \liminf_N N^{-1}\log\E Z_N\geq 100-\log\cosh 41>59.
\]
On the other hand \(H(s)\leq bN\lambda_{\max}(W)/2\) by the
Rayleigh quotient at each time. The Gaussian comparison in
Section~\ref{sec:resolvent} with \(V=0,u=1\) yields \(p_N\leq20\).
Thus a strict quenched--annealed gap occurs here with vanishing
overlap.

The least solution need not be continuous throughout the glass.
Fix \(b=80\). For \(a\geq160\), the preceding comparison gives
\(\chi<1/b\) since \(2b\tanh(a)/a<1\).
For \(0<a\leq160\) suppose that \(\chi=1/2\). As an average of
\(s\otimes s\), \(B\) is positive semidefinite of trace one.
Its nonconstant Fourier eigenvalues occur in equal pairs and
sum to \(1/2\), so each is at most \(1/4\). For \(x=m(s)^2\leq3/4\)
we would have
\[
 (s,Bs)\leq x/2+(1-x)/4\leq7/16 .
\]
The constant loops have quadratic form \(1/2\). Keeping just these
loops in the denominator gives
\(\Prob_{B,0}(x\leq3/4)\leq\cosh(a)e^{-b^2/32}\leq e^{-40}\).
This forces \(\E_{B,0}x>1/2\), a contradiction. Thus \(\chi\)
skips \(1/2\) despite its endpoint limits. The continuity argument
in Section~\ref{sec:comparison} shows why the level \(1/b\) cannot
be skipped for any \(b>1\).

The quantum Parisi variational principle of Manai and Warzel
\cite[Theorems~2.1--2.2]{MWParisi} gives the pressure of the original
model also in the glass. We evaluate the reduced pressure on the
vanishing-overlap side. In the glass our argument leaves the optimizer,
the physical local susceptibility and the law of absolute overlaps
undetermined. The signed obstruction in \eqref{eq:signed} concerns the
unselected Gibbs array. We draw no conclusion about ultrametricity
after taking absolute values or selecting a symmetry sector, or about
the number of overlap levels. A longitudinal field \(h_{\rm ext}\ne0\)
breaks the spin reversal used here. We determine neither the boundary
in such a field nor a zero-temperature critical ratio. All our limits
keep \(a,b\) fixed.

\section{Rigorous enclosures of the continuum boundary}\label{sec:enclosures}

The criterion is implicit, but individual points can be certified
without discretizing imaginary time. We describe the bounds implemented
in the accompanying program \texttt{verify.py}.

\subsection{A uniform estimate for the nonconstant modes}

Every nonzero iterate of \(F\) from zero, as well as \(B\), admits
\eqref{eq:spectrum}. The free kernel has unit mass at \(2a\). Given
an input \(C\) with this representation, the cross term in the tilt
is \(b^2\) times the bilinear form between reflected half paths with
kernel \(C(t+u)\), \(0<t,u<1/2\). This kernel is positive semidefinite
by \eqref{eq:spectrum}. Its bilinear form exponentiates to a positive
semidefinite kernel on half paths by the power series and tensor
powers. Absorb the two within-half factors into the identical
conditional free half measures and integrate over endpoints. This
proves reflection positivity for the next iterate, hence its spectral
representation by Section~\ref{sec:reflection}. The iterates converge
uniformly by monotonicity and continuity of the limit, preserving
midpoint positivity.

For \(l\ne0\) the nonconstant Fourier eigenvalues satisfy
\[
 0\leq \int_{\omega>0}
 \frac{2\omega\tanh(\omega/2)}{\omega^2+(2\pi l)^2}\,\nu_C(\dd\omega)
            \leq \frac{1}{2\pi|l|}<\frac4{25}.
\]
Thus for any sign path and such a kernel of row sum \(d\), including
the zero input, \(x=m(s)^2\) satisfies
\begin{equation}\label{eq:residual}
          (s,Cs)=d x+R_s,\qquad 0\leq R_s\leq(4/25)(1-x).
\end{equation}
For fixed residuals replace \(d\) by a trial scalar \(c\). The tilted
mean of \(x\) increases with \(c\), since its derivative is \(b^2/2\)
times the tilted variance. Split \(u=|m(s)|\) into intervals, with the
atom at \(1\) kept separately. If \(x\in[L,H]\) in a bin, the tilt
at \(c\geq0\) lies between
\[
         \exp(b^2cL/2)\quad\text{and}\quad
         \exp\!\left\{\tfrac{b^2}{2}\big[cH+(4/25)(1-L)\big]\right\}.
\]

\subsection{\texorpdfstring{F\kern0.04em ree}{Free} masses and directed bounds}

Under the unnormalized measure \(\cosh(a)\mu_a\), the variable \(u\)
has an atom of mass one at \(1\) and density \(\sum_{j\geq1}t_j(u)\)
on \((0,1)\), where
\[
 t_1=\frac{a^2}{2},\qquad
 t_{j+1}=t_j\,\frac{a^2(1-u^2)}{4j(j+1)} .
\]
Conditional on \(2j\) flips the uniform spacings have a Dirichlet law
with all parameters one. The proportion of positive time has an equal
mixture of beta laws with parameters \((j+1,j)\) and \((j,j+1)\),
which is \(\operatorname{Beta}(j,j)\). Folding about \(1/2\), rescaling
to \(u\), and multiplying by \(a^{2j}/(2j)!\) gives the terms above.
The density decreases in \(u\), so endpoint rectangles bound the bin
masses. For \(a\leq9\) the sum after term \(40\) is bounded by that
term, since all subsequent ratios are at most \(1/2\).

Multiply the mass intervals by the tilt intervals. For a minimum of
the weighted average of the lower endpoints \(L\), use the upper
weights on a prefix of the sorted bins and the lower weights elsewhere.
Indeed increasing one weight moves the average toward that bin's
value, so an extremum of this form exists even with ties. The maximum
for the upper endpoints \(H\) uses a suffix. The program examines all
splits and uses directed integer rounding. In particular it bounds
exponentials by repeated squaring from
\[
 (1+z/n)^n\leq e^z\leq(1-z/n)^{-n},\qquad
                   0\leq z<n,\quad n=2^{28}.
\]

Starting with \(c=0\) as a lower bound for \(\chi\), evaluate the
minimum using \eqref{eq:residual} for \(C=B\). If the result exceeds
\(c\), it improves the lower bound by monotonicity in the trial scalar.
Conversely, if the maximum at \(c\) is at most \(c\), induction keeps
the row sums of every iterate from zero at most \(c\). These two
arguments give a first bracket at each coupling. They also give
direct checks at five points of the strip \(0<b\leq1\). For instance,
at \(b=1\) the program certifies upper bounds \(0.999,0.83,0.4\)
at \(a=0.1,1,3\), respectively. The two-jump estimate in
Section~\ref{sec:comparison} covers the entire strip.

\subsection{Refining the bounds by Fourier moments}

The estimate \eqref{eq:residual} allows the nonconstant modes to
contribute their full upper bound on every path with small \(x\).
To narrow the brackets we keep their first-order contribution to the
tilt and bound the error. Let \(k=b^2/2\), \(V=4/25\) and
\(\sigma_n=|\int_{\T}s(t)e^{-2\pi\ii nt}\dd t|^2\). For a nonzero
iterate \(C\) or \(B\), write \(\lambda_n\) for its \(n\)-th Fourier
eigenvalue. Then \(R_s=2\sum_{n\geq1}\lambda_n\sigma_n\).
For trial row \(c\) and target \(\theta\) define
\[
 S(c,\theta)=\int (x-\theta)e^{kcx+kR_s}\cosh(a)\,\mu_a(\dd s).
\]
Its sign compares the trial mean of \(x\) with \(\theta\).

For the left endpoint take \(C=B\), \(c=1/b\), and
\(\theta>c\). We certify \(S(c,\theta)>0\). To see why one trial
suffices, suppose \(d=\chi\leq c\). Applying \eqref{eq:comparison}
to \(B+(c-d)P\) against \(B\) bounds the trial mean \(y\) by
\(y\leq d+b^2d(c-d)y\). Since \(b^2d(c-d)\leq1/4\) and
\(b^2dc\leq1\), this implies \(y\leq c\), a contradiction.
Thus \(d>c\) and monotone tilting gives \(\chi\geq y>\theta\).
For the right endpoint take \(c=\theta<1/b\). Check first that
\(d_0=\tanh(a)/a\leq c\). We certify \(S(c,c)<0\) uniformly for
nonzero iterates whose row and preceding rows are at most \(c\).
Induction gives \(\chi\leq c\), and the same uniform bound passes
to \(B\), yielding strict inequality.

Here are the bounds on \(\lambda_n\) used in these tests. In
\eqref{eq:spectrum} put \(h=\omega/2\), \(w=\tanh(h)/h\) with
\(w(0)=1\), and \(p_n=\pi^2n^2\). With expectation under \(\nu_C\),
\[
 d=\E w,\qquad
 \lambda_n=\E\frac{h^2w}{h^2+p_n},\qquad
 \E h^2w\leq a .
\]
The last bound follows by Fatou's lemma applied to
\((1-C(t))/(2t)\) at zero and \(C\geq F(0)\).
Since \(\lambda_1\geq\lambda_n\geq\lambda_1/n^2\) and
\(2\sum_{n\geq1}\lambda_n=1-d\), we have
\[
 \lambda_n\leq\min\{V/n,\ a/p_n,\ 3(1-d)/\pi^2\}.
\]
For \(d\leq c\) we also use
\[
 \lambda_n\geq
     \frac{(1-c)^2}{a-2(1-c)+p_n c}.
\]
Indeed \((1-w)^2/w\leq h^2w-2(1-w)\) follows from
\(\sinh h\geq h\). In particular \((1-w)^2/(h^2w)\leq w\),
with the left side extended continuously at zero. Cauchy--Schwarz applied to \(\E(1-w)\)
gives \((1-d)^2\leq\lambda_n[a-2(1-d)+p_n d]\).
Since \(d<1\) the bracket is positive. Replacing \(d\) by \(c\)
increases the bracket and decreases the numerator.
In the upper test we also bound \(\lambda_n\) from below by
the smaller of its free value and
\[
 \frac{\int\sigma_n e^{kd_0x}\mu_a(\dd s)}
      {\int e^{k[cx+V(1-x)]}\mu_a(\dd s)} .
\]
Indeed \(\lambda_n\) is the mean of \(\sigma_n\) in the preceding
tilt. The first iterate is free, and thereafter the preceding row
lies between \(d_0\) and \(c\), so \eqref{eq:residual} gives the ratio. In the lower test four scalar updates
from a lower bound on \(d_0\) improve the lower bound on \(d\).

Put \(z=kR_s\), \(M=kV\), \(A=1+p(1-x)\). Replace \(e^z\) by
\(1+Az\), with \(p=(e^M-1-M)/M\) rounded up on the left and
\(p=3M/10\) on the right. For \(r=M(1-x)\) we have
\[
 -\tfrac12 p^2(1-x)^2\leq e^z-1-Az
       \leq\max\{0,e^r-1-Ar\}.
\]
The lower bound uses the quadratic Taylor polynomial and the upper
bound uses convexity on \([0,r]\). Both error magnitudes increase
with \(1-x\), as follows for the upper one by factoring out
\((1-x)^2\) in the series before taking the positive part.
In the linear term keep \(1\leq n\leq48\). The omitted contribution
to \(Az\) is between zero and \(Aka(1-x)/p_{49}\) by Parseval.
For each error the program bounds the unfavorable part of its product
with \(x-\theta\) on the same 768 bins, using the upper mass and
exponential bounds. At the atom \(x=1\) these errors vanish.

To integrate the retained terms let \(X_j,Y_{n,j}\) denote the
integrals of \(x^j,x^j\sigma_n\) against \(\cosh(a)\mu_a\).
For \(n\geq1\) they satisfy
\[
 \begin{aligned}
 X_j&=(2j)!\sum_{i\geq0}\binom{i+j}{i}\frac{a^{2i}}{(2i+2j)!},\\
 (a^2+p_n)Y_{n,j}
    &=\frac{a^2X_{j+1}}{2j+1}-2j(2j-1)Y_{n,j-1},
 \end{aligned}
\]
where the last term is zero for \(j=0\). Indeed, for a longitudinal
probe \(v\) set \(r_v=\sqrt{a^2+v^2}\). The unnormalized moment
generating function of \(m\) is \(\cosh r_v\) by the two-state trace.
In the eigenbasis of \(aX+vZ\), the squared diagonal and off-diagonal
entries of \(Z\) are \(v^2/r_v^2\) and \(a^2/r_v^2\).
The diagonal part is constant in time. Integrating the other part,
\((a^2/r_v^2)\cosh(r_v(1-2t))\), against the \(n\)-th cosine gives
\(a^2\sinh(r_v)/[r_v(r_v^2+p_n)]\). This is the generating function
with insertion \(\sigma_n\) by stationarity. Comparing even powers
of \(v\) gives the recurrence.

The program sums \(X_j\) through \(i=100\), bounding the remainder by
the last term, and uses directed integer bounds in the recurrence.
It brackets \(\pi\) by alternating series in Machin's identity
and uses \(25/8<\pi<22/7\) in the coarser spectral inequalities.
For \(e^{tx}\) with \(0\leq t\leq2\), the polynomial through degree
20 has uniform error at most \(2t^{21}/21!\). The resulting intervals
bound each coefficient of \(\lambda_n\) in the signed integral.
Choosing its unfavorable endpoint and adding the error bounds above
gives the strict signs in Table~\ref{tab:bounds}.

\begin{table}[htbp]
\centering
\caption{Certified continuum brackets \(a_-<a_c(b)<a_+\).
The first 48 positive Fourier modes enter explicitly. The error
bounds use 768 equal intervals of \(|m|\) and the separate atom at
\(1\). All decimals are exact.}
\label{tab:bounds}
\smallskip
\begin{tabular}{@{}rrcrc@{}}
\toprule
\(b\) & \(a_-\) & \(b\chi(a_-,b)\) lower bound &
\(a_+\) & \(b\chi(a_+,b)\) upper bound\\
\midrule
1.2 & 0.986 & 1.000179 & 0.990 & 0.999714\\
1.5 & 1.655 & 1.000072 & 1.672 & 0.999989\\
2.0 & 2.531 & 1.000023 & 2.622 & 0.999745\\
2.1 & 2.696 & 1.000235 & 2.805 & 0.999699\\
2.5 & 3.328 & 1.000087 & 3.538 & 0.999892\\
3 & 4.055 & 1.000143 & 4.482 & 0.999732\\
4 & 5.209 & 1.000197 & 6.370 & 0.999722\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Finite checks and their scope}

The program checks the covariance, Hilbert--Schmidt identity and
completion of squares in \eqref{eq:shell} on all \(4096\) ordered pairs
of three-site, two-time configurations. It also enumerates the sign
patterns in \eqref{eq:signed} and compares all pairs of four-vertex
simple graphs in three field patterns. Bonds have strength
\(\log(2)/2\), with the smaller coefficient \(1/3\) used in the
positive difference term of \eqref{eq:comparison}.

For \((N,a)=(4,2),(6,4),(8,5)\) the program uses \(b=3\) and fixed
frustrated inputs \(g_{ij}=\sqrt N\,w_{ij}/12\), with the integers
\(w_{ij}\) listed in lexicographic edge order in the code. These checks
are at prescribed disorder coordinates. They perform no disorder
average. The two global spin-reversal sectors of \(4K\) have integral
matrices of dimension \(2^{N-1}\). Integer power traces and Newton's
identities give both characteristic polynomials. Exact sign tests
isolate as many disjoint roots as their degrees, with widths at most
\(2^{-34}\) after rescaling to \(K\).

For quarter times the program evaluates \(e^{K/4}\) with rational
error bounds. The displayed matrix \(R\) is the pathwise overlap
on one specified two-replica cylinder. The bit masks at times
\(0,1/4,1/2,3/4\) are \((3,4,7,12)\) and \((1,3,6,11)\), with a
set bit denoting spin \(-1\). The program encloses the probability
of this cylinder and checks the overlap average and Gram identity
on it. The thermal table \(Q_{uv}\) is a second moment over all
path pairs at the same bonds, distinct from the spatial insertion
\(Q_N\) of Section~\ref{sec:reflection}. The complete traces give
\[
 \begin{aligned}
 C_{ij}(t)&=\frac{\Tr(Z_i e^{tK} Z_j e^{(1-t)K})}{\Tr e^K},\\
 Q_{uv}&=\av{R(0,0)R(u/4,v/4)}
          =N^{-2}\sum_{i,j} C_{ij}(u/4)C_{ij}(v/4).
 \end{aligned}
\]
This detects finite-size time dependence even though \(\av{R}=0\).
The bound \(\|K\|_{\op}\leq60\) on these inputs permits a Taylor
tail bound by twice the first omitted scalar term at the chosen
orders. Rounding the quarter-step at denominator \(2^{224}\) gives
entry error below \(2^{-223}\) and operator error below \(2^{-215}\).
Telescoping four factors with norms below \(2^{31}\), including
unit-norm spin insertions, costs at most
\(4\cdot2^{-215}2^{93}<2^{-119}\). The normalized partition trace is
at least one. The program uses error allowances \(2^{-110}\) for each
\(C_{ij}\) and \(4\cdot2^{-110}\) for \(Q_{uv}\), and checks the
partition trace by a separate calculation using the same
characteristic polynomials.

\subsection{A separate twelve-site ring}

For the Ising ring of Section~\ref{sec:comparison} take \(M=12\)
and uniform counting measure of mass one in every kernel composition.
Let \(B_M\) be the least fixed point of the finite map \(F_M\) and
\(\chi_M=M^{-1}\sum_j (B_M)_{ij}\). Enumeration by autocorrelations
gives lower bounds by rounded-down iteration and upper bounds by
componentwise supersolutions. For \(b=3,4\) respectively these give
\(b\chi_M>1\) at the left endpoint and \(b\chi_M<1\) at the right
endpoint of
\[
  \left(\frac{4485}{1024},\frac{2247}{512}\right),\qquad
  \left(\frac{197}{32},\frac{1579}{256}\right).
\]

For each of these two couplings the equation \(b\chi_M=1\) has exactly one solution
in the indicated interval. Bond monotonicity makes \(B_M\) entrywise
nonincreasing in \(a\). Equal row sums at two fields would force the
kernels to coincide. At that
common tilt the derivative of an adjacent correlation with respect
to the common neighbor coupling is a sum of nonnegative bond
derivatives. Its own term is a strictly positive variance since
the finite weights have full support. The coupling
\(\tfrac12\log\coth(a/M)\) decreases strictly, ruling out equality
of the two kernels.

Let \(a_*=\inf\{a>0:b\chi_M(a,b)\leq1\}\). The signs place \(a_*\)
between the two endpoints, possibly at one of them. Along a sequence
approaching \(a_*\) from above, finite-dimensional compactness and
continuity of \(F_M\) give a fixed point at \(a_*\) of row sum at most
\(1/b\). By minimality this holds for \(B_M\). If it were strict, the finite
comparison \eqref{eq:comparison} would give
\[
 F_M(B_M+\epsilon P)\leq B_M+
 b^2\epsilon\chi_M\,(\one,F_M(B_M+\epsilon P)\one)P
 < B_M+\epsilon P
\]
for small \(\epsilon>0\), since the coefficient of \(\epsilon P\)
tends to \(b^2\chi_M^2<1\). This strict supersolution has row sum
below \(1/b\) and persists at slightly smaller \(a\), contradicting
the infimum. The endpoint signs put the crossing in the interior.

These brackets apply only to the finite ring. They give no bound
on the error of time discretization. Table~\ref{tab:bounds} uses
the continuous-time loop law directly.

\section*{Code availability}
The accompanying \texttt{verify.py} uses the Python standard library.
It verifies the finite calculations and rational bounds. When
\texttt{main.tex} is present beside it, the program also checks
the source text and all seven rows of Table~\ref{tab:bounds}.
The option \texttt{-{}-check-source} requires that file, and
\texttt{-{}-full} prints the detailed certificates. The thermodynamic
limits and the implications of the inequalities are proved analytically.

\section*{Author contributions and disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}